\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Transferred Lefschetz cycles}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cD}{\mathcal D}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Transferred Lefschetz cycles]{Transferred Lefschetz cycles: optimal generation and Galois descent}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
For an abelian variety over an arbitrary field we describe transfers of intersections of divisors using rational Pontryagin products. A mixed generator pairs a degree-zero zero-cycle with a polynomial in weight-zero curves. In dimension $g$ the sharp uniform bounds on the number of curves are $\max(1,\lfloor g/2\rfloor)$ and $\lfloor(g-1)/2\rfloor$ in the pure and mixed cases. We prove sharpness after evaluation in Chow and determine minimal dimensions for prescribed multiquadratic extensions.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}
Kahn \cite[Remarks~6.1(2) and Proposition~6.2]{KahnCL} asks for a description of the transferred divisor algebra and treats trivial action on geometric N\'eron--Severi classes. Over a general field a product may descend even when its factors do not. We average whole products and track the contribution of degree-zero zero-cycles. Throughout, Chow groups have rational coefficients.

Let $A$ be an abelian variety of dimension $g\ge1$ over a field $k$.
We write $\mathrm{CH}^i$ for classes of codimension $i$ and
$\mathrm{CH}_d$ for classes of dimension $d$. Let $L^*(A)$ denote the subalgebra of the Chow ring generated by divisors and $\widetilde L^*(A)$ the subalgebra generated by transfers of divisor products over finite separable extensions. Degrees of generators below count curve factors under the Pontryagin product.

If $m:A\times A\to A$ is addition then the Pontryagin product is
$x*y=m_*(x\times y)$. A weight-zero curve is a class
$x\in\mathrm{CH}^{g-1}(A)$ satisfying $[u]^*x=u^{2g-2}x$
for all positive integers $u$, where $[u]$ is multiplication by $u$
on $A$. A pure monomial is a Pontryagin product of weight-zero
curves. A mixed monomial has in addition a single zero-cycle of
degree zero. Empty products of curves give the class of the
origin. A normalized transfer is pushforward divided by the field
degree. Denote the finite Galois image on the geometric rational
N\'eron--Severi group by $\Pi$. This group acts on products before
we take invariants.

\subsection{Main results}
The first statement describes the generators. We then measure how many curve factors are necessary and determine which relations survive descent.

\begin{introtheorem}[Transferred intersections]\label{W}
Let $A$ be an abelian variety of dimension $g\ge1$ over a field,
and let $N$ be the order of the Galois image on its rational geometric
N\'eron--Severi group. Over the extension cut out by this image,
use weight-zero curves and zero-cycles. The transferred algebra
$\widetilde L^*(A)$ is generated under Pontryagin product by descents
of invariant pure curve polynomials of degree at most $\min(g,N)$
and normalized transfers of products of one degree-zero zero-cycle
with at most $\min(g-1,N-1)$ curves. Both degree bounds can be
necessary for $N=2$. Independently of $N$, the sharp uniform
bounds for fixed $g$ are $\max(1,\lfloor g/2\rfloor)$ and
$\lfloor(g-1)/2\rfloor$, respectively.
\prooflink{s:kahncycles}
\end{introtheorem}

Sharpness for fixed Galois action requires testing the formal generators in a ring of actual cycles.

The Noether number is the least uniform degree bound for generators
of polynomial invariant rings over characteristic-zero representations
of the given finite group. For a finite abelian group its Davenport
constant is the maximum length of a minimal nonempty zero-sum sequence,
with repetitions allowed.

\begin{introtheorem}[Optimal uniform degrees]\label{Z}
For the acting group $\Pi$ of Theorem~\ref{W}, let $\beta(\Pi)$
be its characteristic-zero Noether number. The pure and mixed bounds
can be replaced by $\min(g,\beta(\Pi))$ and $\min(g-1,\beta(\Pi)-1)$.
For every finite Galois extension of number fields with group $\Pi$,
some abelian variety with that N\'eron--Severi field requires both
degrees $\beta(\Pi)$ and $\beta(\Pi)-1$ simultaneously. For abelian
$\Pi$ the number is the Davenport constant of the dual group.
The numerical algebra has a finite presentation from divisor
intersections and the group action. In Chow all relations reduce to
a finite collection of operators on the input space of zero-cycles.
\prooflink{s:sharp}
\end{introtheorem}

The generators leave a second problem, that of describing the kernel of evaluation on the ground field.

\begin{introtheorem}[Relations over the ground field]\label{AD}
The transfer algebra of Theorem~\ref{W} is the Galois invariant
quotient in Theorem~\ref{t:chow7present}, with relations generated
by averages of principal relations on curves and the complementary
operators specified in Theorem~\ref{t:chow7present}. Over $\C$, logarithms of a generic tuple
of points have no further relations with pure coefficients beyond
the multiplication table and dimension truncation. Here the logarithm of $a\in A(\C)$
means the finite Pontryagin polynomial
$\sum_{j=1}^g(-1)^{j+1}([a]-[0])^{*j}/j$, with $*j$ denoting the
$j$th Pontryagin power. Genericity is over a countable algebraically
closed field defining the variety and a basis of the pure coefficients.
\prooflink{s:generic7}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Each row gives a route to a main result. The left column names the input, the middle column records the operation, and the shaded boxes link to the corresponding statements. The hypotheses of each row are those of the linked result.
\begin{center}
\begin{tikzpicture}[box/.style={rectangle,draw,rounded corners=2pt,align=center,minimum height=8mm,text width=41mm,font=\small},link/.style={-Stealth,thin}]
\node[box,draw=citeblue,dashed] (a0) at (0,-0.0){Kahn and descent};
\node[box] (b0) at (5.15,-0.0){Invariant products};
\node[box,thick,text width=28mm,fill=black!6] (c0) at (9.7,-0.0){Theorem~\ref{W}};
\draw[link] (a0) -- (b0);\draw[link] (b0) -- (c0);
\node[box,draw=citeblue,dashed] (a1) at (0,-1.15){Noether bound};
\node[box] (b1) at (5.15,-1.15){Geometric sharpness};
\node[box,thick,text width=28mm,fill=black!6] (c1) at (9.7,-1.15){Theorem~\ref{Z}};
\draw[link] (a1) -- (b1);\draw[link] (b1) -- (c1);
\node[box,draw=citeblue,dashed] (a2) at (0,-2.3){Principal relations};
\node[box] (b2) at (5.15,-2.3){Chow presentation};
\node[box,thick,text width=28mm,fill=black!6] (c2) at (9.7,-2.3){Theorem~\ref{AD}};
\draw[link] (a2) -- (b2);\draw[link] (b2) -- (c2);
\end{tikzpicture}
\end{center}
\section{Transferred intersections and Kahn's questions}\label{s:kahncycles}
The distinction between invariant products and products of invariants governs the descent of divisor classes. If the
individual divisors are defined only after extension of scalars,
averaging their product can retain information lost by averaging
each divisor separately. Kahn asks in
\cite[Remarks~6.1(2)]{KahnCL} for a description of the resulting
ring in terms of the Pontryagin product. We give a description over
a single finite extension controlled by the action on the
N\'eron--Severi group. It includes a bound for the number of curve
factors required in the generators. The zero-cycle groups are
inputs to the description, just as in
\cite[Proposition~6.2]{KahnCL}.

\subsection{A single field of definition}
Let $A$ be an abelian variety of dimension $g\ge1$ over an arbitrary
field $k_0$. Write $k_s$ for a separable closure and $\Omega$ for
its algebraic closure. We take rational coefficients on Chow groups
throughout this section. Write $L^*(A)$ for the intersection
subalgebra generated by $\mathrm{CH}^1(A)$ and put
\[
 \widetilde L^*(A)=
 L^*(A_{k_s})^{\operatorname{Gal}(k_s/k_0)}
 \ \subseteq\ \mathrm{CH}^*(A).
\]
The inclusion uses rational restriction and transfer, recalled
below. This is the space spanned by transfers of divisor products
over finite separable extensions. Use the Pontryagin product
$x*y=m_*(x\times y)$ for addition $m$ on $A$. It adds dimensions
and has unit $[0]$. In Beauville's grading
\cite{BeauvilleCH,KahnCL}, let
\[
 C=\mathrm{CH}_{1}^{(0)}(A_{k_s})
   =\{x\in\mathrm{CH}^{g-1}(A_{k_s})\mid
          [n]^*x=n^{2g-2}x\ \text{for all } n\ge1\}.
\]
We need the action on this space and on zero-cycles. Their fields
of definition need not have the same size.

\begin{lem}[Descent of the curve space]\label{l:kahncurve}
The Galois action on $C$ factors through the finite image $\Pi$
on $\operatorname{NS}(A_{k_s})_\Q$. Let $L/k_0$ be the finite
Galois extension cut out by its kernel, so
$\operatorname{Gal}(L/k_0)=\Pi$. Restriction identifies
$\mathrm{CH}_{1}^{(0)}(A_L)$ with $C$. Over $k_s$ the ring
$L^*(A_{k_s})$ is the Pontryagin algebra generated by $C$ and
all of $\mathrm{CH}_0(A_{k_s})$.
\end{lem}
\begin{proof}
For finite Galois $M/F$ we have
\[
 \operatorname{Tr}_{M/F}\operatorname{res}_{M/F}=[M:F],
 \qquad
 \operatorname{res}_{M/F}\operatorname{Tr}_{M/F}
        =\sum_{\tau\in\operatorname{Gal}(M/F)}\tau .
\]
These identities follow by push-pull along the finite flat
projection and the decomposition of $M\otimes_F M$. They identify
the rational Chow group over $F$ with the fixed part over $M$.
For an infinite algebraic Galois extension the same assertion
follows since each cycle and each rational equivalence uses only
finitely many coefficients. In detail, choose a finite Galois
field of definition of the cycle. All conjugates agree there as
classes if they agree in the limit, by injectivity of restriction
to every larger finite subextension. Normalized transfer over
the chosen finite field then descends the class.

Fix a symmetric ample class over $k_0$ by adding an ample
divisor to its pullback by $[-1]$. For $g\ge2$ the Lefschetz
isomorphism used in \cite[proof of Lemma~2.2]{KahnCL} identifies
the symmetric divisor classes with $C$ by intersection with the
$(g-2)$nd divided power of this class. This is equivariant.
Symmetric divisor classes map isomorphically to
$\operatorname{NS}(A_{k_s})_\Q$, since $[-1]^*$ is $-1$ on
$\operatorname{Pic}^0$ and $+1$ on the quotient. For $g=1$
both spaces are trivial representations of dimension one.
A finite basis of the N\'eron--Severi space is defined over a
finite separable extension, so $\Pi$ is finite. Galois descent
as above commutes with $[n]^*$ and gives the assertion over $L$.

Over $\Omega$, \cite[Theorem~2]{KahnCL} identifies the divisor
ring with the Pontryagin algebra generated by weight-zero curves
and classes of rational points. Here every closed point is
rational. To pass back to $k_s$, observe that for a finite purely
inseparable extension $E/F$, flat pullback on rational Chow groups
is bijective. Injectivity follows by transfer. For surjectivity,
the projection is a universal homeomorphism, and each integral
subvariety upstairs is the unique reduced inverse image of its
image. Flat pullback of the latter has a positive integer
multiplicity on that subvariety. Dividing by the multiplicity gives
surjectivity on rational cycles. Passage to a filtered union
therefore identifies the Chow groups over $k_s$ and $\Omega$.
The identification respects both products and the weight
decomposition. This proves the assertion also over imperfect
ground fields.
\end{proof}

Put $Z=\mathrm{CH}_0(A_L)$ with its Pontryagin product and
$S=\operatorname{Sym}_\Q C$. Write $S_d$ for its homogeneous
degree $d$ and $P\mapsto P_*$ for evaluation by Pontryagin
products of curve classes. Thus $(1)_*=[0]$. Define
$Z^0=\ker(\deg\colon Z\to\Q)$, so
$Z=\Q[0]\oplus Z^0$ equivariantly. For $P\in S_d$ and $z\in Z$
write
\[
 T(z,P)=\frac1{|\Pi|}\operatorname{Tr}_{L/k_0}(z*P_*) .
\]
A noninvariant curve class can contribute through the component
of the zero-cycle transforming under the dual representation.
This is the reason for keeping a mixed term in the generators.

\begin{thm}[Pontryagin generators for transferred intersections]\label{t:kahntransfers}
For $0\le d\le g$, the dimension-$d$ part of $\widetilde L^*(A)$ is
\begin{equation}\label{eq:kahnimage}
 \widetilde L^{g-d}(A)
   =\operatorname{im}\bigl((Z\otimes_\Q S_d)^\Pi
                     \xrightarrow{\ *\ }\mathrm{CH}_d(A)\bigr)
   =\operatorname{span}_{\Q}\{T(z,P):z\in Z,\ P\in S_d\}.
\end{equation}
The first map is multiplication over $L$ followed by descent.
Writing $N=|\Pi|$, the following spaces generate
$\widetilde L^*(A)$ as a unital Pontryagin algebra.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The descents of $P_*$ for $P\in S_d^\Pi$ and
$1\le d\le\min(g,N)$.
\item The classes $T(z,P)$ with $z\in Z^0$, $P\in S_d$ and
$0\le d\le\min(g-1,N-1)$.
\end{enumerate}
In (ii) degree zero gives exactly the degree-zero zero-cycles over
$k_0$. When $N=1$ this is Kahn's description by weight-zero curves
and zero-cycles over $k_0$.
\end{thm}
\begin{proof}
Let $x\in\widetilde L^{g-d}(A)$. By
Lemma~\ref{l:kahncurve} its restriction to $k_s$ is a finite sum
$\sum_i z_i*(P_i)_*$ with $P_i\in S_d$. Indeed, all zero-cycle
factors combine to one zero-cycle, and dimension forces exactly
$d$ curve factors. Choose a finite Galois extension $M/k_0$
containing $L$ over which the $z_i$ are defined. The equality
already holds over $M$ by injectivity of restriction. Apply
normalized transfer to $L$. Since all the curve factors descend
to $L$, the projection formula for the Pontryagin product
\cite[Lemma~2.3(b)]{KahnCL} gives
\[
 x_L=\sum_i
  \left([M:L]^{-1}\operatorname{Tr}_{M/L}z_i\right)*(P_i)_* .
\]
Averaging once more over $\Pi$ gives the rightmost expression
in \eqref{eq:kahnimage}. Conversely the restriction of each such
transfer is an invariant sum of geometric divisor products by
Lemma~\ref{l:kahncurve}. Over $\Q$, invariant tensors are spanned
by averages of simple tensors, since the averaging operator is a
projection onto the invariants. This gives the first equality as
well. In particular no injectivity of the multiplication map
is needed.

For the bounds, we give the characteristic-zero argument behind
Noether's bound \cite{NoetherK} in a form that handles arbitrary
zero-cycle coefficients. For $a\in C$ form the orbit polynomial
\[
 \prod_{\tau\in\Pi}(t-\tau a)
    =t^N+\sum_{j=1}^N(-1)^j e_j(a)t^{N-j}
       \quad\text{in } S[t].
\]
The coefficients $e_j(a)$ are invariant and homogeneous of
degree $j$. Substituting $t=a$ shows that $a^N$ belongs to
$\sum_{j=1}^N S_j^\Pi S_{N-j}$. This also holds for arbitrary
degree-$N$ monomials, since
\[
 N!\,a_1\cdots a_N
 =\sum_{I\subseteq\{1,\ldots,N\}}(-1)^{N-|I|}
                 \left(\sum_{i\in I}a_i\right)^N .
\]
To check the identity, every monomial missing an index cancels
by pairing the subsets differing at that index. The remaining
monomial has coefficient $N!$. Multiplying by $S_{d-N}$ gives
\[
 S_d=\sum_{j=1}^N S_j^\Pi S_{d-j}
                 \qquad(d\ge N).
\]
When $d>N$, averaging this identity on invariant elements and
pulling invariant factors outside the averages expresses $S_d^\Pi$
as products of invariants of smaller positive degrees. Induction
gives (i). For $Z^0$-valued expressions use instead $d\ge N$.
The same averaging pulls off a positive-degree invariant and
leaves a mixed average of strictly smaller degree. Iteration
stops below $N$. The evaluation of these factorizations is
compatible with descent by the projection formula. In dimension
$g$ every class $z*P_*$ with $\deg z=0$ vanishes, since $P_*$
is a multiple of $[A_L]$ and $z*[A_L]=(\deg z)[A_L]$.
Larger dimensions vanish as well. These observations give
the two truncations. Finally the splitting
$Z=\Q[0]\oplus Z^0$ separates the two kinds of generators, and
normalized transfer of a restricted zero-cycle is the original
zero-cycle. This proves the last assertions.
\end{proof}

Formula~\eqref{eq:kahnimage} gives a finite list of curve
monomials to test after a basis of $C$ is chosen. It can be
made more explicit when the representation is a sum of sign
characters. The combinatorial reduction below is the elementary
abelian case of the relation between invariant monomials and
zero-sum sequences, as in Schmid's treatment of invariants of
finite groups \cite{SchmidK}.

\begin{cor}[Sign characters]\label{c:kahnsigns}
Suppose $\Pi\simeq(\Z/2)^m$. Choose a basis of $C$ consisting
of eigenvectors, and write its characters additively in
$\Pi^\vee\simeq\mathbb F_2^m$. In
Theorem~\ref{t:kahntransfers}(i) it suffices to use monomials
whose characters sum to zero and whose proper nonempty
subsequences have nonzero sum. They have length at most $m+1$.
In (ii) it suffices to use monomials with linearly independent
characters, hence length at most $m$, multiplied by zero-cycles
in the eigenspace of their character sum. Both dimension
truncations still apply.
\end{cor}
\begin{proof}
The commuting involutions split over $\Q$ by the projectors
$(1\pm\tau)/2$. On $Z^0$ the decomposition is valid without
a finite-dimensionality assumption. A monomial indexed by
$\alpha_1,\ldots,\alpha_d$ survives the average with a coefficient
of character $\beta$ precisely when
$\beta+\sum_i\alpha_i=0$, by cancellation of the signs of every
nontrivial character. Split off a minimal nonempty zero-sum
subsequence whenever possible. All but one of its terms must
be independent, since a dependence over $\mathbb F_2$ gives a
zero-sum subset. Each such factor has length at most $m+1$.
The remaining sequence is independent for the same reason.
It is empty for a pure invariant and has the required total
character for a mixed term.
\end{proof}

For a product of powers of pairwise geometrically nonisogenous
elliptic curves over a number field this sign hypothesis holds.
Indeed a polarization embeds the geometric N\'eron--Severi
space into the geometric endomorphism algebra by
$D'\mapsto \phi_{\rm pol}^{-1}\phi_{D'}$
\cite[Proposition~17.2]{MilneKAV}. The latter is a product
of matrix algebras over $\Q$ and the CM fields. Write $K$ for the number field and $D$ for the compositum of
the imaginary quadratic endomorphism fields, taking $D=\Q$ if
there are none. Each matrix unit between copies of the same
elliptic curve is defined over $K$. On an elliptic factor an
endomorphism is determined by its differential at the origin,
since a nonzero isogeny in characteristic zero is separable.
In a $K$-basis of the tangent line the differential realizes the
endomorphism field as scalars, with the usual Galois action.
Thus the action factors through $\operatorname{Gal}(KD/K)$, an
elementary abelian $2$-group. Compare the realization calculation
in Section~5~\cite{series5}. One must use the image on N\'eron--Severi classes here.
On a single CM elliptic curve it is trivial even if the CM field
is missing. On its square the graph classes can detect the missing
field.

\subsection{A mixed generator that cannot be removed}
Numerical equivalence kills every mixed generator of
Theorem~\ref{t:kahntransfers}(ii). One might therefore try to
generate the Chow ring in the theorem using all zero-cycles
over the ground field together with the pure invariants.
The following example tests that proposal in dimension three.

\begin{prop}[A necessary mixed curve]\label{p:kahnmixed}
Over $\Q$ take
\[
 E\colon y^2=x^3-x,\qquad F\colon y^2=x^3+x-1,\qquad
 A=E^2\times F .
\]
Here $\Pi$ has order two. The Pontryagin algebra generated by
$\mathrm{CH}_0(A)$ and the descents of all $P_*$ with
$P\in S^\Pi$ is strictly contained in $\widetilde L^*(A)$.
In particular the mixed degree bound $N-1=1$ is necessary.
\end{prop}
\begin{proof}
Write $L=\Q(i)$ and let $j$ on $E$ be
$(x,y)\mapsto(-x,iy)$. First, $E$ and $F$ are geometrically
nonisogenous. At the good prime $7$ their point counts are
$8$ and $11$, respectively. Indeed the numbers of affine points
for successive $x=0,\ldots,6$ are
$(1,1,0,0,2,2,1)$ and $(0,2,2,2,2,0,2)$.
The Frobenius polynomials are $t^2+7$ and $t^2+3t+7$.
The first has two roots of $7$-adic valuation $1/2$. The
second has valuations $0,1$ because the roots are integral,
their sum is a unit and their product has valuation one.
An isogeny over a finite extension would identify the rational
$\ell$-adic Tate modules there for $\ell\ne7$. At a place over
$7$ of residue degree $f$ this equates the multisets of $f$th
powers of the two pairs of Frobenius roots, impossible by the
valuation calculation.

The Rosati-symmetric geometric endomorphisms of $E^2$ are
Hermitian matrices over $\Q(i)$ of rational dimension four.
Over $\Q$ the fixed matrices are symmetric matrices of dimension
three. The N\'eron--Severi space of $F$ has dimension one.
There are no cross terms by nonisogeny. Thus
\cite[Proposition~17.2]{MilneKAV} gives $\Pi=\operatorname{Gal}(L/\Q)$
and $\dim C^\Pi=4$. A basis of $C^\Pi$ consists of the two
coordinate curves of $E^2$, its diagonal, all with last coordinate
zero, and the last coordinate curve $F$. These classes have
weight zero since each is an intersection of two symmetric divisors pulled back from
origins by the two defining homomorphisms. Independence follows
from the nonzero mixed K\"unneth component of the diagonal and
the distinct remaining coordinate components.

On $E_L^2$ put $D'=[\Gamma_j]-[\Gamma_{-j}]$. On $F_L$ let
$P=(0,i)$. This point has infinite order. Under the isomorphism
$(x,y)\mapsto(-x,iy)$ from $y^2=x^3+x+1$ to $F$, it comes from
$(0,1)$. The double of the latter has $x$-coordinate $1/4$.
For any point on this source curve with $v_2(x)<0$ the duplication
formula gives
\[
 v_2\left(\frac{x^4-2x^2-8x+1}{4(x^3+x+1)}\right)=v_2(x)-2 .
\]
Indeed the leading powers of $x$ in numerator and denominator
each have strictly smallest valuation before the factor $4$.
Hence the successive doubles are distinct.

Both $D'$ and $[P]-[-P]$ change sign under conjugation. The
product $Y=D'\times([P]-[-P])$ therefore descends to
$\widetilde L^2(A)$. It is a mixed generator, since over $L$
it is the Pontryagin product of $D'\times[0]$ with the difference
of the two points on the last coordinate. To test it, let
$p,q$ denote the projections of $A_L$ onto $E_L^2,F_L$ and form
\[
 \Lambda(x)=q_*(p^*D'\cdot x)\ \in\mathrm{CH}_0(F_L)
       \qquad(x\in\mathrm{CH}_1(A_L)).
\]
Each of the two graphs has self-intersection zero by translation
to a disjoint coset. Their intersection consists of the four
points of $\ker(2j)$, all transverse. Hence
$\Lambda(Y)=-8([P]-[-P])\ne0$, using
$\operatorname{Pic}^0(F_L)=F(L)$ and the infinite order of $P$.

In dimension one the proposed smaller algebra is spanned by
$z*c$ with $z\in\mathrm{CH}_0(A)$ and $c\in C^\Pi$, since
dimensions add. After restriction to $\overline\Q$ each is a sum
of translates of the four basis curves. On a translate of the
last coordinate curve the pulled-back line bundle from $E^2$
is trivial. On each of the other three, $q$ is constant and
the intersection degree is zero. Indeed translation preserves
the numerical class and $D'$ is anti-invariant while each
untranslated curve is invariant. Thus $\Lambda$ kills the
whole proposed dimension-one space by injectivity of restriction
on rational Chow groups. This proves the strict containment.
\end{proof}

\subsection{Simplicity and a quadratic transfer}
Kahn's Question~6.3 has a variant about simple numerical motives.
The question points to the functor (4.1) of \cite{KahnCL}, which
uses the smaller ring $L^*$. Kahn also records immediately after
the question an argument of O'Sullivan giving a negative answer
in general, even over a separably closed field. We distinguish
the two categories for a family where all geometric classes are
already accounted for. This will also show that the degree-two
bound for a group of order two in Corollary~\ref{c:kahnsigns}
can be necessary.

\begin{cor}[Numerical motives generated by elliptic products]\label{c:kahnnum}
Let $A$ be an abelian variety over a number field $K$ which is
geometrically isogenous to a product of elliptic curves. In the
category with transfers, the natural functor on the numerical tensor
subcategory generated by $Lh(A)$ is an equivalence onto the numerical
tensor subcategory generated by $h(A)$. In particular every simple
object there remains simple. If all geometric endomorphisms of $A$
are defined over $K$, these assertions hold for the functor of
\cite[(4.1)]{KahnCL} as well.
\end{cor}
\begin{proof}
On every geometric power of $A$ the Betti class of an algebraic
cycle is a sum of products of divisor classes, by
\cite{ImaiCat,KahnFull}. An isogeny induces an isomorphism on
rational cohomology and transports rational divisor classes in
both directions by a rational inverse isogeny. As in the proof
of Proposition~5.1~\cite{series5}, choose the representatives over
a finite extension. Equality of cohomology classes implies
numerical equality, since the degree of every complementary
intersection is computed by the cohomological pairing. The
normalized transfer then gives a representative over $K$ in the
image of $\widetilde L^*$. Conversely, a numerically trivial
cycle over $K$ remains numerically trivial geometrically.
Indeed a geometric test cycle is defined over some finite
extension, and the projection formula computes the intersection
number against its transfer as the extension degree times
the intersection number upstairs. This proves equality of
the spaces of numerical correspondences on all powers, also
with twists. Taking matrices and corners by projectors gives
full faithfulness on the generated subcategories. Every
projector on the target lifts and splits, so the functor is
essentially surjective. The equivalence preserves simplicity.

If the geometric endomorphisms descend, the same is true on
every power by the matrix description of its endomorphisms.
The polarization embedding above shows that the
N\'eron--Severi action there is trivial. Thus all symmetric
rational divisor classes descend. Since any divisor and its
symmetric part are numerically equivalent, the geometric
products can now be represented by products of divisors over
$K$. This proves the last assertion.
\end{proof}

There is a converse in the product family just considered.
The key example is an idempotent on a symmetric square. To avoid
a convention about signs, $\operatorname{Sym}^2 V$ in what follows
is the summand whose Betti space is the ordinary symmetric square.
It is cut out using the modified symmetry. With the unmodified
geometric interchange on two degree-one factors this means using
its negative in the symmetrizer.

\begin{prop}[A CM obstruction in the smaller category]\label{p:kahncm}
Let $A/K$ be a product of positive powers of pairwise geometrically
nonisogenous elliptic curves over a number field. All the simple
objects in the numerical subcategory generated by $Lh(A)$ for
the functor \cite[(4.1)]{KahnCL} remain simple if and only if
every CM field of the factors lies in $K$.

More precisely, if $E$ is a factor with CM field
$D_0=\Q(\sqrt{-a})\not\subset K$, $a>0$, then the symmetric
square of $V=Lh^1(E)$ is simple in the smaller category and
splits in ordinary numerical motives. The splitting projector
belongs to the image of $\widetilde L^2(E^4)$ but lies outside
the image of $L^2(E^4)$ modulo numerical equivalence. Thus
quadratic pure generators in Theorem~\ref{t:kahntransfers}
cannot always be omitted when $N=2$.
\end{prop}
\begin{proof}
If all CM fields are present, the matrix description of geometric
endomorphisms gives the hypothesis of Corollary~\ref{c:kahnnum}.
Otherwise choose the indicated $E$. By projections and the origin
sections $V$ is a summand of $Lh^1(A)$. The relevant morphism
spaces on its powers are exactly the corners of the spaces for
$E$ in the smaller category. Indeed the subcategory is full
and the splitting maps belong to it.

In the smaller numerical category the group on $V$ is
$\mathrm{GL}_2$. One can apply the calculation for
$\mathrm{LMot}_{\rm num}(K)_0$ in \cite[\S5.5, first
paragraph]{KahnCL}. The endomorphisms over $K$ are $\Q$,
so their centralizer is the whole linear group, and on a
two-dimensional space every invertible map is a symplectic
similitude. To see directly the constraint on the endomorphisms
we need, the geometric class of any $K$-divisor on $E^4$ is
represented, via the product polarization, by a symmetric
matrix in $\mathrm{M}_4(\Q)$, because
$\operatorname{End}^0_K(E)=\Q$. These are spanned by the
matrices $u u^{\mathsf t}$ for integral column vectors $u$,
obtained by pulling the origin divisor back along the
corresponding homomorphisms $E^4\to E$. The diagonal matrices
come from coordinate vectors, and subtracting the two diagonal
terms for $u=e_i+e_j$ gives the elementary symmetric pair.
Consequently all these divisor classes transform by the
determinant under the diagonal $\mathrm{GL}_2$ on the four
Betti planes. Products of two transform by its square, which
is precisely cancelled by the two twists for a correspondence
on $E^2$. Their endomorphisms therefore commute with
$\mathrm{GL}_2$.

The symmetric square of the standard plane has only scalar
endomorphisms commuting with $\mathrm{GL}_2$. The diagonal torus
first makes the endomorphism diagonal on $e_1^2,e_1e_2,e_2^2$.
The shear $e_2\mapsto e_1+e_2$ then equates all three entries by
comparing the image of $e_2^2$. Faithfulness and semisimplicity of
the smaller numerical category give simplicity.

Let $j=\sqrt{-a}\in\operatorname{End}^0_{KD_0}(E)$, acting on
first cohomology. The conjugate of $j$ is $-j$, so $j\otimes j$
descends by averaging, even though $j$ itself does not. Let $e$
denote the symmetric-square projector on $V^{\otimes2}$. Over
$KD_0$ form
\[
 P=\tfrac12 e\bigl(1+a^{-1}j\otimes j\bigr)e .
\]
The tensor commutes with the interchange of factors and its
square is $a^2$ times the identity. Hence $P^2=P$. The two
eigenvalues of $j$ on a split Betti plane are $\sqrt{-a}$
and $-\sqrt{-a}$. On the two square vectors $j\otimes j$
has eigenvalue $-a$, and on the symmetric mixed vector it has
eigenvalue $a$. Thus $P$ has rank one on a space of dimension
three. All these maps over $KD_0$ are given by divisor
correspondences and their compositions, by
\cite[Theorem~1 and Corollary~4.1]{KahnCL}. Normalized transfer
of $P$ represents its descent in $\widetilde L^2(E^4)$.
Idempotence can be checked after restriction by injectivity.
The Betti rank calculation distinguishes the two summands
numerically by \cite[Theorem~3]{KahnCL}. The preceding scalar
endomorphism calculation excludes membership in the smaller
numerical ring.

Finally, $\Pi$ on $E^4$ has order two. Its image has order at
most two by the endomorphism calculation, and conjugation acts
nontrivially on the off-diagonal graph divisor of $j$ after
clearing denominators. In matrix terms the off-diagonal pair
$j,-j$ is Rosati symmetric and changes sign. In
Theorem~\ref{t:kahntransfers}(ii) every mixed term is numerically
zero since a zero-cycle of degree zero is numerically zero and
the Pontryagin product and transfer respect numerical equivalence.
The degree-one pure generators descend to weight-zero curves
over $K$ and are in $L^*(E^4)$ by \cite[Theorem~2]{KahnCL},
which also makes that space stable under the Pontryagin product.
If these sufficed, $P$ would belong to the smaller numerical
ring, a contradiction.
\end{proof}

For example take $E\colon y^2=x^3-x$ over $\Q$. The automorphism
$(x,y)\mapsto(-x,iy)$ has square $[-1]$ and its conjugate is its
negative as a group endomorphism. The displayed projector then
uses $a=1$. This example also explains why one must specify the
ground field when using generation by divisor classes in
\cite[Theorem~1, Corollary~2 and Proposition~3.2]{KahnFull}.
Over a small ground field, literal generation by divisors over
that field would contradict Proposition~\ref{p:kahncm}. The
argument in Section~5~\cite{series5} uses geometric generation and
arithmetic fullness with descent as in \cite[(4.3)]{KahnCL}.

The numerical variant concerns decomposition of objects. The
original projector question in \cite[Question~6.3]{KahnCL}
asks about a specified Chow correspondence exhibiting the
motive of a smooth projective variety as a summand. A simple
numerical object need not itself be such a whole motive.
Accordingly the calculation with $P$ addresses the variant
and the necessity of transfers. It does not decide that
Chow membership problem.

\begin{proof}[Proof of Theorem~\ref{W}]
The generation statement is Theorem~\ref{t:kahntransfers}. Proposition~\ref{p:kahnmixed} forces the mixed bound and Proposition~\ref{p:kahncm} forces the pure bound for an action of order two.
The dimension bounds and their optimality are proved in
Theorems~\ref{r18:kahncut} and~\ref{r18:kahnsharp}.
\end{proof}

\section{Degrees of transferred generators}\label{s:vii}
The component test used integral degrees of invariant tensors.
A different degree problem arises in the arithmetic of transferred
cycles. The description in Section~\ref{s:kahncycles} separates the finite
Galois action on curves from the possibly infinite-dimensional space
of zero-cycles. This separation allows a refinement in two steps.
We first keep the actual representations in the invariant-theoretic
calculation. We then impose the relations of the abelian variety.
The distinction matters for Kahn's question
\cite[Remarks~6.1(2), Proposition~6.2]{KahnCL}, since an invariant
polynomial can survive every formal degree test and evaluate to zero.

\subsection{The two spaces of generators}
Retain $A,k_0,k_s,L,\Pi,C,Z,Z^0,S$ of
Theorem~\ref{t:kahntransfers}. All coefficients are rational, including
in positive characteristic. Grade the ring $R$ with the Pontryagin
product by $R_d=\widetilde L^{g-d}(A)$ for $0\le d\le g$, with zero
spaces in other degrees. Put
\[
 B=S^\Pi,\qquad B_+=\bigoplus_{i>0}B_i,\qquad
 \mathcal Q=S/B_+S,\qquad M=(Z^0\otimes S)^\Pi .
\]
Here $\mathcal Q$ denotes the classical algebra of coinvariants
for a polynomial representation. Write $\operatorname{top}$ for
the greatest nonzero degree, with value $-\infty$ on the zero space.
Define
\[
 \beta(C)=\operatorname{top}(B_+/B_+^2),\quad
 b(C)=\operatorname{top}\mathcal Q,\quad
 b(C;Z^0)=\operatorname{top}(Z^0\otimes\mathcal Q)^\Pi .
\]
Use the same definitions for a finite-dimensional rational
$\Pi$-module $V$ in place of $C$, and let $\beta(\Pi)$ and $b(\Pi)$
be the respective suprema of $\beta(V)$ and $b(V)$. Using
$\operatorname{Sym} V$ in place of the coordinate algebra of $V$
amounts to dualizing the input. These group bounds belong to classical
invariant theory \cite{NoetherK,SchmidK,CzDomVII,KohlsSezerVII}.
We give the argument over $\Q$ to exhibit where the coefficient
module of cycles enters.

\begin{thm}[Bounds from the curve and zero-cycle representations]\label{t:viicoin}
Choose homogeneous lifts to $B_+$ of a basis of $B_+/B_+^2$ and
to $M$ of a basis of $(Z^0\otimes\mathcal Q)^\Pi$. Evaluate them by
Theorem~\ref{t:kahntransfers}, using the coefficient $[0]$ for
the first family. They generate $R$ as a unital algebra, with
the following sufficient ranges for the two families.
\[
 1\le d\le\min\{g,\beta(C)\},\qquad
 0\le d\le\min\{g-1,b(C;Z^0)\}.
\]
An empty range contributes nothing. The bounds satisfy
\[
 b(C;Z^0)\le b(C),\qquad
 \beta(C)\le b(C)+1\le b(\Pi)+1=\beta(\Pi)\le|\Pi|.
\]
Before evaluation the two quotients give precisely the
indecomposable generators of the algebra $B$ and the minimal
homogeneous generators of the $B$-module $M$, respectively.
\end{thm}
\begin{proof}
Averaging over $\Pi$ is a projection and commutes with any
equivariant map. In particular it lifts invariant vectors across
surjections by averaging arbitrary lifts. The kernel of the
map $M\to(Z^0\otimes\mathcal Q)^\Pi$ consists of the invariants
in $Z^0\otimes B_+S$. Express such a tensor as a finite sum
$\sum_j b_j u_j$ with $b_j\in B_+$ and $u_j\in Z^0\otimes S$.
Averaging leaves the $b_j$ fixed and replaces the $u_j$ by
elements of $M$. The reverse inclusion is immediate. Thus
\[
                M/B_+M\simeq(Z^0\otimes\mathcal Q)^\Pi .
\]
This argument uses only finite sums, even when $Z^0$ has no
finite basis.

In positive degree a homogeneous element of $B$ differs from a
linear combination of the selected lifts by products of elements
of smaller positive degree. Induction proves algebra generation.
The corresponding difference in $M_d$ is a sum of $B_j M_{d-j}$
with $j>0$. Induction starting at degree zero proves module
generation. Conversely every homogeneous generating family
must span the corresponding quotient, and a basis lift loses
this property on deletion of any member. Since
$(Z\otimes S)^\Pi=B\oplus M$ using the unit of $Z$, these two
generation statements suffice for the algebra. The evaluation
is onto by Theorem~\ref{t:kahntransfers}. Dimension kills degrees
above $g$, and $z*[A]=\deg(z)[A]$ kills $M_g$. Indeed each
geometric point translates $A$ onto itself. This proves the ranges.

For the group statements replace $C$ by $V$ in $S,B,\mathcal Q$.
The orbit polynomial and polarization in the proof of
Theorem~\ref{t:kahntransfers} put $S_{|\Pi|}$ inside $B_+S$,
so $b(V)\le|\Pi|-1$. If $d>b(V)+1$, write $S_d=V S_{d-1}$
and expand $S_{d-1}$ in $B_+ S$. Each term in $S_d$ then has
a positive invariant factor and a residual factor of degree
at least one. Averaging the latter proves $B_d\subseteq B_+^2$.
This gives $\beta(V)\le b(V)+1$. The first inequality of the
statement follows by inspection of the graded spaces.

For the reverse inequality on suprema, put $a=b(V)$ and
$W=(\mathcal Q_a)^\vee$. In the bidegree $(a,1)$ part of
$\operatorname{Sym}(V\oplus W)$ lift the identity tensor of
$\mathcal Q_a\otimes W$ to an invariant by averaging. A product
of two positive invariants of this bidegree maps to zero there.
Indeed, after taking bihomogeneous components one factor has
$W$-degree zero and hence positive $V$-degree. It belongs to
$B_+$ and vanishes on passage to $\mathcal Q$. The identity is
nonzero, so $\beta(V\oplus W)\ge a+1$. Taking suprema proves the
claimed equality, including when $a=0$. This is the
coinvariant description of the Noether number
\cite{CzDomVII,KohlsSezerVII}.
\end{proof}

\subsection{Abelian images and character supports}
When $\Pi$ is abelian one can discard its unused characters. Extend
the coefficients to a splitting field of $\Pi$ in characteristic
zero. Write $\widehat\Pi$ additively and denote the sets of weights
in $C$ and $Z^0$ by $\Sigma$ and $\Xi$, respectively. This scalar
extension affects the cycle coefficients only. It commutes with
invariants by the averaging projection, with homogeneous products
by bilinearity and with quotients by flatness. Thus the degrees
calculated after splitting are the rational degrees.

A sequence in $\Sigma$ permits repetitions. Denote its length by
$|u|$ and sum by $\sigma(u)$. A zero-sum-free sequence has no
nonempty subsequence of sum zero. An atom is a nonempty sequence of
sum zero with no proper nonempty zero-sum subsequence. For a finite
abelian group $H$, let $D(H)$ be the Davenport constant, the maximum
atom length in $H$. This is the zero-sum interpretation of invariants
used by Schmid and developed further in \cite{SchmidK,CzDomVII}.

\begin{thm}[Support formulas for the two degree tests]\label{t:viidav}
With maximum of the empty set $-\infty$, one has
\[
\begin{aligned}
 \beta(C)&=\max\{|u|:u\text{ an atom in }\Sigma\},\\
 b(C)&=\max\{|u|:u\text{ zero-sum-free in }\Sigma\},\\
 b(C;Z^0)&=\max\{|u|:u\text{ zero-sum-free in }\Sigma,\
                                  -\sigma(u)\in\Xi\}.
\end{aligned}
\]
The empty sequence is allowed in the last two lines. In particular
$\beta(\Pi)=D(\widehat\Pi)$ and $b(\Pi)=D(\widehat\Pi)-1$.
\end{thm}
\begin{proof}
Choose eigenbases, using the character idempotents also on the
possibly infinite coefficient module. A monomial in the curve
basis is invariant just when its weight sequence sums to zero.
Those invariant monomials factoring into two positive invariant
monomials span $B_+^2$. Since distinct monomials are linearly
independent, the remaining positive invariant monomials form a
basis modulo this square. Their weight sequences are exactly the
atoms. The ideal $B_+S$ is spanned by monomials divisible by any
positive invariant monomial, so the complementary basis of
$\mathcal Q$ consists of zero-sum-free monomials. Tensoring each
survivor with the opposite weight space of $Z^0$ gives precisely
the fixed part. Repeated weights can use repeated powers of a
single variable. Thus every listed sequence actually occurs.

Deleting one entry of an atom leaves a zero-sum-free sequence.
Conversely, append $-\sigma(u)$ to a zero-sum-free sequence $u$
in the full group. A proper nonempty zero-sum subsequence would
either be in $u$ or have a nonempty zero-sum complement in $u$.
Both are impossible. The new sequence is an atom, also for $u$
empty. The regular representation over $\Q$ has every character
after splitting, so the full-group bounds are attained in the
suprema.
\end{proof}

For $\widehat\Pi=(\Z/2)^m$ a zero-sum-free sequence is a linearly
independent list over $\mathbb F_2$. This recovers
Corollary~\ref{c:kahnsigns}. With $\Sigma$ consisting just of zero
and a basis for $m\ge1$, the only atoms are the singleton zero and
two equal basis vectors. The pure bound falls to two. The mixed
bound can still reach $m$ if $\Xi$ contains the sum of all basis
vectors. If $\Xi=\{0\}$ only the empty sequence survives. These
calculations measure formal generator spaces. We now determine
what the geometry removes from them.

\section{The numerical presentation and its Chow lift}\label{s:viinum}
The finite part of the calculation admits a test by intersection
numbers. A difficulty in such a test is to prove that pairing against
divisor products detects the desired classes. For arbitrary Chow
cycles this would require extra hypotheses. Here the two inputs are
the splitting of the divisor algebra by Beauville weight and the
semisimplicity theorem for numerical Lefschetz motives
\cite{BeauvilleCH,KahnCL}. We use the corrected text of
\cite{KahnCL} throughout.

\subsection{A top-degree functional}
Over $k_s$ put $\cD_d=L^{g-d}_{(0)}(A_{k_s})$ for $0\le d\le g$,
using the subscript for Beauville weight, and set
$\cD=\bigoplus_d\cD_d$ with the Pontryagin product. We use $[0]$
and $[A]$ as the respective bases in dimensions zero and $g$.
Define $\varphi:S\to\Q$ by $P_*=\varphi(P)[A]$ on $S_g$ and by
zero off $S_g$. This is a $\Pi$-invariant linear functional.

\begin{lem}[Purity and duality]\label{l:viipair}
Evaluation $S\to\cD$ is surjective and identifies every $\cD_d$
with a space of classes defined over $L$. For $x\in\cD_d$ and
$y\in\cD_{g-d}$,
\[
                     x*y=\deg(x\cdot y)[A].
\]
This pairing is perfect, including on the two $\Pi$-fixed spaces.
The map $R$ to numerical classes has kernel the sum of its strictly
positive Beauville weights. Its image is canonically isomorphic,
as a graded algebra, to $\cD^\Pi$.
\end{lem}
\begin{proof}
A divisor class separates into a symmetric part and a class in
$\operatorname{Pic}^0_\Q$ by the two projectors for inversion.
Their weights are zero and one. Consequently all divisor products
in codimension $p$ are sums of weights $0,\ldots,p$, and all
positive weights are algebraically trivial. Indeed a product with
at least one algebraically trivial factor is algebraically trivial.
The weight-zero space maps isomorphically to the numerical divisor
algebra by \cite[Lemma~2.4]{KahnCL}, using the splitting for abelian
varieties of O'Sullivan \cite{OSulVII}. In particular its top
codimension is one-dimensional. The origin has weight zero by
$[n]_*[0]=[0]$, and belongs to the divisor algebra by
Lemma~\ref{l:kahncurve}. This proves the assertion about the unit.

For a class of dimension $d$ and weight $s$, multiplication by $n$
acts by pushforward as $n^{2d+s}$. This follows from the defining
pullback eigenvalue and $[n]_*[n]^*=n^{2g}$. Since $[n]$ commutes
with addition, the weights add for Pontryagin products. In the
description by Lemma~\ref{l:kahncurve} the only weight-zero
coefficients among zero-cycles are multiples of $[0]$. Projection
onto weight zero therefore proves surjectivity of $S\to\cD$.
As all curves descend to $L$, so do these products.

To find the coefficient of $[A]$ in $x*y$, pull back by the
origin. Addition is smooth and its fiber at the origin is
$a\mapsto(a,-a)$. Compatibility of refined intersection with
proper pushforward \cite[Chapter~6]{FultonFive} identifies the
coefficient with $\deg(x\cdot[-1]^*y)$. Every weight-zero divisor
product is a sum of products of symmetric divisors, so inversion
fixes $y$.

For perfectness, use the category of numerical Lefschetz motives
over $k_s$ in \cite[Theorem~3 and \S4.3]{KahnCL}. In the
correspondence description, classes in complementary codimensions
on $A$ are morphisms between a Tate object and the motive of $A$,
in opposite directions with matching twist. Explicitly, with the
convention that a degree-$j$ correspondence from $X$ to $Y$ has
codimension $\dim X+j$ on $X\times Y$, use a correspondence of
degree $g-d$ from a point and one of degree $d-g$ back. Their
composition is the degree of the intersection. A Tate object is
simple here, since the category is semisimple and its endomorphism
ring is $\Q$. Every nonzero morphism out of it admits a left
inverse and every nonzero morphism into it admits a right inverse.
This supplies a complementary divisor class in both directions.
The spaces are finite-dimensional, being spanned by products of
classes from a finite basis of the geometric N\'eron--Severi
space. Lifting by Lemma~2.4 of \cite{KahnCL} proves perfectness
on $\cD$. If one input is invariant, averaging the complementary
class preserves its pairing. This proves perfectness on invariants.

Finally all the weight projections commute with descent. A class
defined over $k_0$ which is numerically zero after extension is
numerically zero over $k_0$ by preservation of intersection
degrees. Conversely, a nonzero invariant weight-zero class has an
invariant complementary class by the preceding paragraph. This
test class descends to $k_0$, so the original class cannot vanish
numerically there. Products respect the weights, giving the
asserted algebra isomorphism.
\end{proof}

\subsection{Relations by finite matrices}
The algebraic principle behind the following presentation is the
description of graded Poincar\'e duality algebras generated in
degree one by their top form, as in
\cite[Theorem~8.1]{KavehVII}. We apply it before taking the fixed
part. The fixed part may need generators of higher degrees.

\begin{thm}[Intersection matrices and a finite presentation]\label{t:viinum}
For $0\le d\le g$ define
\[
 I_d=\{P\in S_d:\varphi(PQ)=0\ \text{for every }Q\in S_{g-d}\},
 \qquad I_d=S_d\quad(d>g).
\]
Then $I=\bigoplus_d I_d$ is the kernel of $S\to\cD$. Writing
$R_{\rm num}$ for the numerical image, one has canonical isomorphisms
\[
        B/(B\cap I)\ \simeq\ \cD^\Pi\ \simeq\ R_{\rm num}.
\]
For $P\in B_d$ only $Q\in B_{g-d}$ are needed in the test.
Intersection numbers on powers of $A$ and the representation
on $C$ determine a finite multiplication table and a presentation
by generators and relations of both $\cD$ and $\cD^\Pi$. The
same tables hold for their weight-zero Chow representatives.
\end{thm}
\begin{proof}
The pairing of $P_*$ against $Q_*$ is $\varphi(PQ)$ by
Lemma~\ref{l:viipair}. Surjectivity in the complementary degree
and perfectness identify its left kernel with the kernel of
evaluation in each degree. Above $g$ dimension gives the entire
kernel. This proves the ideal assertion. Exactness of invariants
gives the displayed quotient, and averaging $Q$ proves the smaller
test.

For explicit input, let $m_g:A^g\to A$ be addition. For curves
$c_1,\ldots,c_g\in C$, the projection formula gives
\[
 \varphi(c_1\cdots c_g)
   =\deg\bigl((c_1\times\cdots\times c_g)\cdot m_g^*[0]\bigr).
\]
Here $[0]=H^g/\deg(H^g)$ for a symmetric ample divisor $H$ by
Lemma~\ref{l:viipair}. The curves are products or sums of products
of symmetric divisor classes by Lemma~\ref{l:kahncurve} and the
weight decomposition. Hence the formula uses only intersections
of divisors on $A^g$. This also works for $g=1$.

Use bases of $S_d$ or $B_d$, the latter obtained as the image of
the averaging matrix. Form the rectangular matrix
$(\varphi(P_i Q_j))_{ij}$ for complementary degrees. Choose a
maximal independent set of rows in each degree. The corresponding
polynomials represent a basis modulo the kernel. For two selected
polynomials in degrees $d,e$ with $d+e\le g$, compute the row of
their product against the degree-$(g-d-e)$ basis. Expand this row
uniquely in the selected rows of degree $d+e$. For $d+e>g$ take
zero. This gives all structure constants.

Introduce one polynomial variable for every selected positive-degree
element. Impose, on every pair including repetitions, the relation
that its product equals the linear combination just computed.
The resulting algebra surjects onto the desired algebra. Each
replacement reduces the number of variables in a monomial by at
least one. Thus the quotient is spanned by the unit and the single
variables. Their images are a basis, proving injectivity without
any assumption on the order of reduction. All equalities hold in
weight-zero Chow by the kernel calculation.
\end{proof}

In particular the genuine pure generator count in dimension $d$
is obtained by subtracting from $\dim\cD_d^\Pi$ the rank of the
matrix of all products of two positive complementary summands
of $d$ in $\cD^\Pi$. This calculation takes the geometric relations
into account. The required intersection numbers and the Galois
action are inputs. The argument does not construct a basis of
geometric divisors from equations of an arbitrary abelian variety.

\section{Chow relations relative to zero-cycles}\label{s:viichow}
Intersection numbers cannot distinguish the positive weights of $R$.
One can nevertheless isolate their relations by finite matrices of
operators on the zero-cycle input. The key point is to split a
map of correspondences before it acts on zero-cycles. Splitting
its action after passing to numerical zero-cycles would discard
the entire degree-zero subgroup.

\subsection{The operators required on zero-cycles}
We first describe how to evaluate a weight-zero correspondence.
The interaction of endomorphisms with the Lefschetz decomposition
of abelian motives is studied more generally by Moonen
\cite{MoonenVII}. The elementary calculation here uses only the
fiber of a divisor at a point, a polarization and interpolation.
For a correspondence $U$ from $A$ to $A$, write
$U_\#z=(p_2)_*(p_1^*z\cdot U)$.

\begin{lem}[Action of symmetric divisor products]\label{l:viiaction}
Over a field $F$, let $U\in L^g_{(0)}(A_F\times A_F)$ be a sum
of products of symmetric divisor classes defined over $F$.
On $\mathrm{CH}_0(A_F)$ its action is a finite rational linear
combination of $f_*$ for endomorphisms $f$ of $A_F$, including the
zero endomorphism. The same expression works after any extension
of $F$.
\end{lem}
\begin{proof}
Clear denominators in the factors. For a line bundle on $A_F^2$
representing one of the symmetric classes, its restriction to
$\{x\}\times A$ has class
\[
                           D+\ell(x).
\]
Here $D$ is the symmetric restriction at zero and
$\ell:A_F\to A_F^\vee$ is a homomorphism. Indeed, tensor by the
inverse of the pullback of the zero fiber along $p_2$ and rigidify
along $A_F\times\{0\}$ by a bundle from the first factor. The
family then defines a pointed morphism to the Picard variety,
since the parameter space is connected and the zero fiber is
trivial. A pointed morphism of abelian varieties is a homomorphism
by rigidity \cite[\S\S1, 8--11]{MilneKAV}. Symmetry is needed
only for the class of the constant part in rational Chow.

For a geometric point $x$, refined restriction to its fiber gives
$U_\#[x]$ as the product of the corresponding restrictions, extended
linearly. Expand into terms containing $r$ variable factors
$\ell_i(x)$ and $g-r$ constant divisors. Put $a=g-r$. For $a>0$
the identity
\[
 a!\,D_1\cdots D_a
   =\sum_{J\subseteq\{1,\ldots,a\}}(-1)^{a-|J|}
                      \left(\sum_{j\in J} D_j\right)^a
\]
follows by cancellation of monomials missing a factor. Fix a
symmetric ample line bundle of class $H$ over $F$. Each $D^a$
on the right is a rational combination of $(D+tH)^a$ for $a+1$
distinct sufficiently large integers $t$. Indeed the value at zero
of this polynomial of degree at most $a$ is given by interpolation,
and all those twists are ample. For $a=0$ use $H^0=1$. It suffices
to treat
\[
                  D^{g-r}\ell_1(x)\cdots\ell_r(x)
\]
with $D$ symmetric in rational Chow and ample.

Let $\lambda_D:A_F\to A_F^\vee$ send $y$ to
$\tau_y^*D-D$, where $\tau_y$ is translation by $y$ and the map
is defined using the chosen ample line bundle. This is an isogeny.
There is an isogeny in the opposite direction whose composition
with $\lambda_D$ on the dual is multiplication by an integer
$n>0$ \cite[\S\S8, 11, 13]{MilneKAV}. Composing it with the
$\ell_i$ gives $F$-endomorphisms $f_i$ satisfying
$\lambda_D f_i=n\ell_i$. For integers $t_i$, put $f=\sum_i t_i f_i$.
Over the algebraic closure we have
\[
 \left(D+n\sum_{i=1}^r t_i\ell_i(x)\right)^g
       =\tau_{f(x)}^*(D^g)=\deg(D^g)[-f(x)] .
\]
The second equality uses the top weight-zero calculation of
Lemma~\ref{l:viipair}. The coefficient of $t_1\cdots t_r$ on
the left is
\[
                \frac{g!}{(g-r)!}\,n^r
                     D^{g-r}\ell_1(x)\cdots\ell_r(x).
\]
Interpolation separately on $\{0,\ldots,g\}$ in each variable
expresses this coefficient as a fixed rational combination of
the values on the right. For $r=0$ the value is $\deg(D^g)[0]$.
The coefficients are independent of $x$, and the classes on the
right are pushforwards of $[x]$ by actual endomorphisms.

Geometric points generate zero-cycles over an algebraic closure.
For any extension of $F$, restriction to its own algebraic closure
is injective with rational coefficients by finite transfer and
passage to the limit as in Lemma~\ref{l:kahncurve}. Proper
pushforward and the correspondence action commute with field
extension. The formula therefore holds over every such field.
\end{proof}

\subsection{A projector for every relation space}
The coefficient ring $Z$ still refers to $L$, the splitting field
of the curve space. On $A^2$ there can be additional divisor
classes. Choose a finite Galois extension $L'/k_0$ inside $k_s$
containing $L$ and defining a basis of the geometric symmetric
divisor classes of $A^2$. Such a choice exists by finite generation
of the N\'eron--Severi group modulo torsion and symmetrization.
Write $G'=\operatorname{Gal}(L'/k_0)$ and $H'=\operatorname{Gal}(L'/L)$.
All operators over $L'$ below act on inputs from $L$ by restriction
followed, when necessary, by normalized transfer back to $L$.

\begin{thm}[All relations relative to the zero-cycle input]\label{t:viiproject}
For each $0\le d\le g$ there is a $\Pi$-equivariant idempotent
$E_d$ on $Z\otimes\cD_d$ such that
\[
 \ker\left(\Psi_d:Z\otimes\cD_d\longrightarrow\mathrm{CH}_d(A_L),
                  \quad z\otimes x\longmapsto z*x\right)
                       =\ker E_d.
\]
In a rational basis of $\cD_d$ the entries of $E_d$ are finite
rational combinations of the operators
\[
              [L':L]^{-1}\operatorname{Tr}_{L'/L}\,
                    f_*\,\operatorname{res}_{L'/L},
             \qquad f\in\operatorname{End}_{L'}(A_{L'}).
\]
The matrices can be constructed using linear equations for divisor
products and the calculation of Lemma~\ref{l:viiaction}. One has
\[
                 R_d\simeq E_d\bigl((Z\otimes\cD_d)^\Pi\bigr).
\]
For representatives in this last image the product is ordinary
multiplication in $Z\otimes\cD$ followed by $E_{d+e}$ in dimension
$d+e\le g$, and is zero in larger dimensions.
\end{thm}
\begin{proof}
Fix a basis $x_1,\ldots,x_h$ of $\cD_d$. If $h=0$ take the zero
map. Otherwise let $\delta(a,b)=b-a$ and put $T_i=\delta^*x_i$
in codimension $g-d$ on $A_L^2$. Their row $T$ acts on the $h$
copies of zero-cycles by $\Psi_d$. Indeed the isomorphism
$(a,c)\mapsto(a,a+c)$ changes $p_1^*z\cdot\delta^*x_i$ into
$z\times x_i$ under pullback and the second projection into
addition. The $T_i$ are weight-zero divisor products since
$\delta$ is a homomorphism and $x_i$ is a sum of symmetric
divisor products geometrically.

Over $k_s$ consider $T$ first in the numerical Lefschetz category,
as a row of degree $-d$ correspondences, or equivalently as a map
after twisting the target. Semisimplicity
\cite[Theorem~3]{KahnCL} gives a column $U$ of degree $d$
correspondences such that
\[
                             TUT=T .
\]
In detail, split the source as the kernel and a complement, and
the target as the image and a complement. Use the inverse from
the image to the chosen source complement and zero on the
other target summand. The entries of $U$ have codimension $g+d$
on $A^2$. By \cite[Lemma~2.4, Theorem~4 and (4.6)]{KahnCL}
the numerical correspondences have unique weight-zero Lefschetz
lifts compatible with composition. Thus the displayed identity
holds in rational Chow for the lifted column and for the given
$T$. Equivalently, composition is pullback, intersection and
pushforward on $A^3$, preserves the divisor subspaces by
\cite[Theorem~1]{KahnCL}, and preserves weight zero by the
eigenvalue formula in Lemma~\ref{l:viipair}. Its weight-zero
numerical equality therefore lifts by injectivity. All the
entries have representatives over $L'$ by its choice.

For precision about the basis action, let $\rho(\sigma)$ be
defined by $\sigma x_i=\sum_j x_j\rho(\sigma)_{ji}$ for
$\sigma\in G'$. Then $\sigma T=T\rho(\sigma)$, with $\sigma$
acting on entries. Applying $\sigma$ to $TUT=T$ and cancelling
the rightmost matrix shows that
$T\rho(\sigma)(\sigma U)T=T$. Replace $U$ by the average of
$\rho(\sigma)(\sigma U)$ over $G'$. The equation is linear in
$U$, and the average satisfies $\rho(\sigma)(\sigma U)=U$.
For $\sigma\in H'$ the matrix $\rho(\sigma)$ is the identity.
Each entry thus descends to $L$ by rational transfer. The identity
$TUT=T$ holds there by injectivity of restriction.

Set $E_d=(UT)_\#$ on columns of zero-cycles. The equality
$(UT)^2=UT$ follows by composition. Also
$\sigma(UT)=\rho(\sigma)^{-1}(UT)\rho(\sigma)$, which is exactly
equivariance on columns with the diagonal action. We have
$\Psi_d E_d=\Psi_d$ and $E_d=U_\#\Psi_d$. The first identity
gives $\ker E_d\subseteq\ker\Psi_d$, the second gives the reverse.
The matrix entries of $UT$ over $L'$ are weight-zero divisor
products in codimension $g$, so Lemma~\ref{l:viiaction} applies.
Restricting inputs and transferring back with the factor
$[L':L]^{-1}$ computes their descended actions.

For an explicit linear system, take a spanning list $u_j$ of
products of $g+d$ basis divisors on $A^2$ for the entries of $U$.
For each entry of $TUT-T$ impose zero intersection degree against
every $u_j$. The unknowns are the coefficients of the column in
this list. Perfectness from Lemma~\ref{l:viipair} applied to
$A^2$ shows that these equations are sufficient, since the
difference has codimension $g-d$ on $A^2$. Compositions are
computed by pulling the factors to triple products and pushing
to the outside pair. Their intersection degrees with a test class
can thus be computed before pushforward by the projection formula.
Larger powers suffice for iterated compositions. After solving
and averaging, the same complementary pairing in codimension $g$
expresses the entries of $UT$ as sums of symmetric divisor
products for the preceding lemma. This describes finite linear
algebra given the geometric divisor data, intersection numbers and
their Galois action.

By Theorem~\ref{t:kahntransfers} and the quotient $S\to\cD$,
the image of $\Psi_d$ on invariant columns descends to $R_d$.
On the image of $E_d$ it is injective, since an idempotent is the
identity there. It has the same range since $\Psi_d E_d=\Psi_d$.
Finally $\bigoplus_d\Psi_d$ is a homomorphism for Pontryagin
products. Applying the projector to a product therefore selects
the unique representative in the indicated image. This proves
the multiplication rule and its independence up to the stated
isomorphism of all choices of the splitting.
\end{proof}

\subsection{Generator spaces after all products}
The preceding theorem reduces a relation to equality of zero-cycles
over $L$. It assumes these zero-cycle groups with their laws and the
indicated operations. It does not decide rational equivalence from
equations of cycles. One further quotient records exactly how the
mixed generators can disappear through products of other mixed
classes.

\begin{cor}[Indecomposables in the transferred Chow algebra]\label{c:viiind}
Let $D=\cD^\Pi$, let $D_+=\bigoplus_{d>0}D_d$ and let $J$ be the
kernel of $R\to R_{\rm num}$. The augmentation ideal
$F=D_+\oplus J$ of $R$ satisfies $F^{g+1}=0$ and
\[
            F/F^2\simeq
       D_+/D_+^2\ \oplus\ J/(D_+J+J^2).
\]
Under Theorem~\ref{t:viiproject}, $J_d$ is represented by
$E_d((Z^0\otimes\cD_d)^\Pi)$. In each dimension a homogeneous
basis of the displayed quotient lifts to a minimal generating
family of the augmented algebra when the lifts lie in $F$.
\end{cor}
\begin{proof}
The augmentation takes degree on $R_0$ and vanishes on higher
dimensions. A homogeneous component of dimension $d$ and weight
$s$ satisfies $0\le d+s\le g$ by the divisor expansion in
Lemma~\ref{l:viipair}. Both indices add under multiplication.
The only summand with $d+s=0$ is $\Q[0]$, so every product of
$g+1$ members of $F$ vanishes. The weight-zero part is the
subalgebra $D$ and all positive weights comprise the ideal $J$.
In particular $F^2=D_+^2\oplus(D_+J+J^2)$, as claimed.

The image of $Z^0\otimes\cD_d$ consists of positive weights because
$Z^0$ is exactly the positive-weight part of $Z$. The complementary
summand $[0]\otimes\cD_d$ maps isomorphically onto $\cD_d$, so
every positive-weight class in the image comes from the former
space. Moreover each operator on zero-cycles in
Theorem~\ref{t:viiproject} preserves the kernel of degree by
functoriality of proper pushforward and the transfer formula.
This proves the assertion about $J_d$.

Let $W$ span the chosen lifts in $F$. Then $F=W+F^2$.
Expanding products gives $F^r=W^r+F^{r+1}$ for $r\ge1$, since a
term containing one factor from $F^2$ lies in $F^{r+1}$.
Iterating to $g+1$ proves generation. The images of any set
of augmented generators must span $F/F^2$, since all products
of length at least two vanish there. Removing any of the chosen
lifts destroys this property.
\end{proof}

This gives two different levels of information about the question
in \cite[Remarks~6.1(2)]{KahnCL}. The numerical calculation is a
finite presentation in terms of divisor intersections. The Chow
calculation is relative to zero-cycles, with a finite list of
operators for testing relations in every dimension. Neither
finite-dimensionality of the rational zero-cycle group nor an
effective general test for rational equivalence is required.

\section{Sharpness on products of Weil restrictions}\label{s:sharp}

The bounds of Theorem~\ref{t:viicoin} apply before evaluation
in the Chow ring. An indecomposable polynomial gives no lower
bound until one can still distinguish it from products of cycles.
We construct abelian varieties on which both extremal degrees
survive simultaneously. The construction works for every finite
Galois extension of number fields. For multiquadratic extensions
we will need only two elliptic coordinates per character.

We use rational coefficients and the notation of
Section~\ref{s:kahncycles}. Degrees in the Pontryagin algebra are
dimensions of cycles. Pure classes are descents of $P_*$ for
$P\in S_d^\Pi$. Mixed classes are linear combinations of
$T(z,P)$ with $z\in Z^0$ and $P\in S_d$. We allow the unit
$[0]$ in every subalgebra below. Optimality for one family
will be tested while retaining the other family in all degrees.

\subsection{Multilinear obstructions}

Classical polarization and restitution
\cite[\S4]{KraftSharp} separate the factors of a polynomial into
distinct positions and recover their product. This lets us assign
each position its own elliptic isogeny class later. In this section
the indexed letters $R_i$ and $B_i$ denote modules and abelian
varieties attached to positions. For rational $\Pi$-modules $R_1,\ldots,R_r$
put $M_I=\bigotimes_{i\in I}R_i$, with $M_\varnothing=\Q$.
For $I\subseteq\{1,\ldots,r\}$ define
\[
 \begin{aligned}
 D_I&=\sum_{\varnothing\ne J\subsetneq I}
            M_J^\Pi\otimes M_{I\setminus J}^\Pi
                 \ \subseteq M_I^\Pi,\\
 J_I&=\sum_{\varnothing\ne J\subseteq I}
            M_J^\Pi\otimes M_{I\setminus J}
                 \ \subseteq M_I .
 \end{aligned}
\]
We restore the original order of positions in each summand.
Set $I_r=\{1,\ldots,r\}$ and $I_0=\varnothing$.

\begin{lem}[Regular representations in distinct positions]\label{l:sharpreg}
Let $r=\beta(\Pi)=b(\Pi)+1$ as in
Theorem~\ref{t:viicoin}. With $R_i=\Q[\Pi]$ for every $i$, both
\[
       M_{I_r}^\Pi/D_{I_r}
       \qquad\text{and}\qquad
       \bigl((M_{I_{r-1}}/J_{I_{r-1}})\otimes R_r\bigr)^\Pi
\]
are nonzero.
\end{lem}
\begin{proof}
Choose a finite dimensional module $V$ and a homogeneous
invariant $f$ of degree $r$ in $\operatorname{Sym}V$ outside
the square of the positive invariant ideal in the invariant
ring. The supremum is attained since the degrees are bounded
integers. Send $v\in V$ to the sum of its copies in $V^{\oplus r}$
and take the component linear in each position. This gives an
invariant tensor in $V^{\otimes r}$. Multiplication of all
positions sends it to $r!f$, since every assignment of the $r$
factors of a monomial to distinct positions occurs once.
Membership in $D_{I_r}$ for these copies of $V$ would express
$r!f$ as a sum of products of positive invariants, a contradiction.

For the second assertion take a module $V'$ with a nonzero
coinvariant in degree $r-1$. Polarize a representative in exactly
$r-1$ positions. Membership in $J_{I_{r-1}}$ would put
$(r-1)!$ times the representative in the ideal generated in
$\operatorname{Sym}V'$ by the positive invariants. In degree
zero we simply take $1\in\Q$.

We may replace each position by a regular representation.
Sending the distinguished generators of sufficiently many
copies of $\Q[\Pi]$ to a basis gives a surjection onto the
given module. Averaging a linear section makes it equivariant,
by Maschke's argument. Embed each position by such a section
and project independently onto the regular summands. If every
projected tensor belonged to the indicated sum $D$ or $J$,
then inclusion, summation and retraction would put the original
tensor in that sum. These maps preserve the indicated subspaces
by equivariance in each position. Thus some choice of one
regular summand per position works for each obstruction separately.

Finally, if $u\in M_{I_{r-1}}$ has nonzero image modulo
$J_{I_{r-1}}$, then $\sum_{\sigma\in\Pi}\sigma u\otimes e_\sigma$
is invariant for the left regular action in the last position.
Its coefficient at $e_1$ is $u$, so its image in the second
space is nonzero.
\end{proof}

\subsection{Elliptic factors and intersection maps}

Permutation modules will let us reduce the dimension for abelian
groups. Let $L/k_0$ be a finite Galois extension of number
fields with group $\Pi$. Take nonempty transitive $\Pi$-sets
$X_i=\Pi/H_i$ for $1\le i\le r$ whose disjoint union has faithful
action. Write $n_i=|X_i|$, $R_i=\Q[X_i]$ and $K_i=L^{H_i}$.
For $i<r$ choose elliptic curves $E_i/\Q$ with $j(E_i)=1/p_i$
for distinct primes $p_i\ge5$ different from $31$. For example,
with $t=j/(1728-j)$ one can take $y^2=x^3+3tx+2t$.
For the final factor use
\[
 E_r\colon y^2=x^3+x+1,\qquad P=(0,1),\qquad
 B_i=\operatorname{Res}_{K_i/k_0}(E_{i,K_i}),\qquad
 A=\prod_{i=1}^r B_i .
\]
The duplication argument in Proposition~\ref{p:kahnmixed}
shows that $P$ has infinite order. Here $j(E_r)=6912/31$.

All these curves have geometric endomorphism ring $\Z$ by
integrality of singular moduli and the classification of
endomorphism rings in characteristic zero. They are pairwise
geometrically nonisogenous. Indeed a prime-degree isogeny gives
a relation by the classical modular polynomial, integral and
monic in the target variable. Thus integrality of $j$ at a
fixed finite place passes to the target, and the dual isogeny
gives the converse. Filtering a finite kernel over the algebraic
closure by subgroups of prime successive orders proves the
claim for any isogeny. Our $j$-invariants have distinct primes
of nonintegrality. For these classical elliptic curve facts see
\cite[Lectures~12, 19 and 20, in particular Theorems~19.17
and 20.3 and Corollary~20.13]{SutherlandK}.

By Weil restriction, $(B_i)_L=\prod_{x\in X_i}E_{i,L}$,
with Galois action permuting the coordinates and acting on
coefficients \cite[before Lemma~13.3]{WeilSharp}. Denote by
$h_{ix}:A_L\to E_{i,L}$ the coordinate projection, by
$H_{ix}=h_{ix}^*[0]$ the divisor and by $c_{ix}$ the coordinate
elliptic curve with all other coordinates zero. Their intersection
degrees are the entries of the identity matrix. We shall also
use all the other weight-zero curves, since these too may occur
in generators of lower degree.

\begin{lem}[Decomposition of the curve space]\label{l:sharpblocks}
The field cut out by the geometric N\'eron--Severi action on
$A$ is $L$. There is an equivariant decomposition
$C=\bigoplus_{i=1}^r C_i$ into spaces spanned by curves in
the individual $B_i$ through the origin. The maps
\[
 \iota_i:R_i\longrightarrow C_i,\quad e_x\longmapsto c_{ix},
 \qquad
 \pi_i:C_i\longrightarrow R_i,\quad
 c\longmapsto\sum_{x\in X_i}\deg(H_{ix}\cdot c)e_x
\]
are equivariant and $\pi_i\iota_i=1$.
\end{lem}
\begin{proof}
With the product polarization the geometric rational endomorphisms
are $\prod_i M_{n_i}(\Q)$ with transpose involution. This follows
from nonisogeny and the computation of the individual endomorphism
rings. All matrices are defined over $L$. By the Rosati description
\cite[Proposition~17.2]{MilneKAV}, the geometric N\'eron--Severi
space has dimension $\sum_i n_i(n_i+1)/2$ and is fixed over $L$.
The coordinate divisor classes are independent by their pairings
with the coordinate curves. The permutation action on them is
faithful by hypothesis. This proves the field assertion.

In each block take its coordinate curves and the diagonals
in each unordered pair of coordinates, setting all remaining
coordinates of $A$ to zero. Each is cut out by $\dim A-1$
independent coordinate or difference equations. They are fibers
of split projections after an integral change of coordinates in
that block. Thus their cycle classes are products of symmetric
divisors and have weight zero. To separate the diagonal in
positions $x,y$ of block $i$, use the divisor
\[
        (h_{ix}+h_{iy})^*[0]-H_{ix}-H_{iy}.
\]
It pairs with that diagonal by $4-1-1=2$ and with every other
listed curve by zero, by restriction to the parametrizing
elliptic curve. A constant map pulls a line bundle back to
a trivial bundle. The coordinate pairings now give independence
of the full list. Its size is $\dim C$ by
Lemma~\ref{l:kahncurve} and the preceding dimension calculation.
Grouping the basis by blocks gives the assertion, including
equivariance and the splitting formula.
\end{proof}

We now test cycles over $L$. In the pure test we record degrees.
In the mixed test we leave one block available for an elliptic
point. This extra coordinate is needed because a degree-zero
zero-cycle is invisible to numerical intersection pairings.

Choose a $\Pi$-invariant linear functional
$\lambda:E_r(L)\otimes_\Z\Q\to\Q$ taking $P$ to $1$. Such
a functional exists by extending from the line through $P$ and
averaging, since $P$ is rational over $\Q$. Define $a:Z\to R_r$
by taking its $x$-coordinate to be
\[
 a(z)_x=\lambda\bigl(\operatorname{alb}((h_{rx})_*z)\bigr).
\]
Here $\operatorname{alb}$ subtracts the degree times the origin
and uses $\operatorname{Pic}^0(E_r)=E_r$ with the identification
$Q\mapsto[Q]-[0]$. On geometric points this simply adds the
points with their multiplicities. The map $a$ is equivariant
and has a section in $Z^0$ sending $e_x$ to
$z_x=[P_x]-[0]$, where $P_x$ is $P$ in coordinate $(r,x)$
and zero elsewhere. For arbitrary zero-cycles,
\begin{equation}\label{eq:sharpder}
 a(z*z')=\deg(z)a(z')+\deg(z')a(z).
\end{equation}
Indeed, over the algebraic closure expand the cycles as sums of
points and use $h_{rx}(u+v)=h_{rx}(u)+h_{rx}(v)$. The equality
of the sums holds over $L$ by injectivity on rational points
after tensoring with $\Q$, so one can then apply $\lambda$.

Put $I=I_r$ and $I'=I_{r-1}$. Define equivariant linear maps
on $\mathrm{CH}_r(A_L)$ and $\mathrm{CH}_{r-1}(A_L)$ respectively
by their arrays of coefficients
\[
 \begin{aligned}
 \mathcal P(y)_{(x_i)_{i\in I}}
     &=\deg\left(y\cdot\prod_{i\in I} H_{ix_i}\right),\\
 \mathcal M(y)_{(x_i)_{i\in I'}}
     &=a\left(y\cdot\prod_{i\in I'} H_{ix_i}\right).
 \end{aligned}
\]
Their targets are $M_I$ and $M_{I'}\otimes R_r$. Both are
defined on Chow classes by intersection and proper pushforward
\cite{FultonFive}.

\begin{prop}[Quotients detected after evaluation]\label{p:sharpquot}
Write $U$ for the subalgebra generated by all mixed classes
and pure classes of degree $<r$, and $W$ for the subalgebra
generated by all pure classes and mixed classes of degree $<r-1$.
Restriction and the two tests induce surjections of vector spaces
\[
 \begin{aligned}
 \widetilde L^{g-r}(A)/U_r
      &\longrightarrow M_I^\Pi/D_I,\\
 \widetilde L^{g-r+1}(A)/W_{r-1}
      &\longrightarrow ((M_{I'}/J_{I'})\otimes R_r)^\Pi,
 \end{aligned}
\]
where $g=\dim A$ and subscripts on subalgebras denote dimension.
The first test is numerical.
\end{prop}
\begin{proof}
Consider a zero-cycle $z$ multiplied under $*$ by one curve
from each of a list of blocks, repetitions allowed. Use a list of
length $r$ for $\mathcal P$ and $r-1$ for $\mathcal M$.
If a tested block is missing, the result of the test is zero.
Indeed, after expansion of $z$ into geometric points the addition
map on each summand is constant in that block. The corresponding
divisor pulls back to zero as a first Chern class, so the
projection formula gives the vanishing. This computation may be
made over the algebraic closure by rational restriction and
transfer as in Lemma~\ref{l:kahncurve}.

The lengths force exactly one curve in each tested block in
every surviving term. For curves $v_i\in C_i$ the formulas are
\[
 \begin{aligned}
 \mathcal P(z*v_1*\cdots*v_r)
    &=\deg(z)\bigotimes_{i\in I}\pi_i(v_i),\\
 \mathcal M(z*v_1*\cdots*v_{r-1})
    &=\left(\bigotimes_{i\in I'}\pi_i(v_i)\right)\otimes a(z).
 \end{aligned}
\]
In fact addition on distinct blocks gives the exterior product.
A geometric point of $z$ translates this product independently
in each block. The intersection degrees are unchanged since
translates of a divisor are algebraically equivalent. In the
second formula the projection to the last block is constant at
the translating point's last coordinate. Its pushforward after
intersection is that point with multiplicity the product of the
degrees. Summing gives the equality before applying $\lambda$,
as in \eqref{eq:sharpder}. The empty product gives the same
formula when $r=1$.

To see surjectivity, lift any invariant tensor in the pure
target to $M_I^\Pi$ and replace its basis vectors by the
$c_{ix}$. In the mixed target lift to
$(M_{I'}\otimes R_r)^\Pi$ using averaging. Replace the first
$r-1$ positions by coordinate curves and the last by $z_x$.
The Pontryagin products descend by Theorem~\ref{t:kahntransfers}.
The two formulas and $\pi_i\iota_i=1$ recover the chosen lifts.

It remains to check every product of the allowed generators.
Choose invariant representatives in $Z\otimes S$ as in
\eqref{eq:kahnimage}, using $[0]$ for a pure coefficient and
averaging for transfers. Give $S$ the multigrading by the $C_i$
of Lemma~\ref{l:sharpblocks}. Each multihomogeneous component
of a representative is invariant because the blocks are stable.
Only squarefree multidegrees on pairwise disjoint subsets
covering the tested positions can contribute, by the missing
block argument. On a subset $J$ a pure component then maps by
the $\pi_i$ to $M_J^\Pi$.

In degree $r$, any mixed factor kills the degree of the
zero-cycle coefficient, since degree is multiplicative under
$*$. Products of the remaining generators have at least two
positive pure factors, each of degree $<r$. Separating one
factor from the rest puts the result in $D_I$.
In degree $r-1$, products of pure generators alone are killed
by $a([0])=0$, and two or more mixed factors are killed by
\eqref{eq:sharpder}. A single mixed factor of degree $<r-1$
requires a positive pure factor on some nonempty subset of
$I'$. Its invariant image puts the entire term in
$J_{I'}\otimes R_r$. For $r=1$ there is no allowed mixed
factor. This proves both factorizations, including products
with arbitrary permitted zero-cycles. Finally $\mathcal P$
uses only degrees of intersections with divisors.
\end{proof}

\subsection{Simultaneous optimality}

The quotients above let us compare the uniform bounds with
actual cycles. In particular, the coefficient of a mixed
generator may range over the entire degree-zero Chow group.
The elliptic point enters only to exhibit a class detected
by the second quotient.

\begin{thm}[Attainment for every finite Galois extension]\label{t:sharpall}
For every finite Galois extension $L/k_0$ of number fields
with group $\Pi$, there is an abelian variety $A/k_0$ of
dimension $|\Pi|\beta(\Pi)$ with N\'eron--Severi field $L$
for which the least sufficient pure and mixed bounds of
Theorem~\ref{t:kahntransfers} are respectively
$\beta(\Pi)$ and $\beta(\Pi)-1$. Each bound is necessary even
if the opposite family is allowed in all degrees. The pure
bound is necessary already modulo numerical equivalence.
\end{thm}
\begin{proof}
Take $r=\beta(\Pi)$, $X_i=\Pi$ with left translation, and
the abelian variety of Lemma~\ref{l:sharpblocks}. The asserted
dimension is the sum of the sizes of the sets. Both targets
of Proposition~\ref{p:sharpquot} are nonzero by
Lemma~\ref{l:sharpreg}. Thus neither subalgebra suffices.
The pure obstruction factors through numerical equivalence
also over $k_0$, by the projection formula for restriction and
transfer of the testing cycles. The reverse bounds follow from
Theorem~\ref{t:viicoin}, since $g\ge r$. For $\Pi=1$ the mixed
bound means that one needs degree-zero zero-cycles, as witnessed
by $[P]-[0]$.
\end{proof}

Every finite group occurs here if the base number field may
vary. Indeed, embed it in a symmetric group, realize that
symmetric group over $\Q$ and take the fixed field of the
subgroup \cite[Aside~5.41]{FieldsSharp}. This use of the
classical symmetric group construction leaves the inverse
Galois problem over a prescribed base field untouched.

\begin{cor}[Smaller examples for abelian groups]\label{c:sharpabel}
Suppose $\Pi$ is abelian. Let $\alpha_1,\ldots,\alpha_r$ be
a minimal zero-sum sequence of maximal length
$r=D(\widehat\Pi)$ in its complex character group. Both bounds
are attained with
\[
        \dim A=\sum_{i=1}^r\operatorname{ord}(\alpha_i).
\]
In particular, for every multiquadratic extension of rank
$m\ge1$, pure degree $m+1$ and mixed degree $m$ are necessary
on a single abelian variety of dimension $2(m+1)$.
\end{cor}
\begin{proof}
Take $H_i=\ker\alpha_i$ in the construction. The characters
generate $\widehat\Pi$. Otherwise delete the last term and
append a character outside the subgroup they generate. The
result is zero-sum-free of length $r$, which is impossible
since adjoining the negative of its sum would give a minimal
zero-sum sequence of length $r+1$. Thus the action on the
disjoint union is faithful. The sizes of the sets are the
displayed orders.

Over $\C$, the character $\alpha_i$ occurs in $\C[X_i]$
with vector
$v_i=\sum_{x\in X_i}\alpha_i(x)^{-1}e_x$, where we evaluate
the character on the quotient. The tensor of all $v_i$ is
invariant. Projection in every position onto the indicated
character line kills $D_I$, since no nonempty proper subsequence
has sum zero. The same projection kills $J_{I'}\otimes R_r$
after scalar extension, since even the entire prefix is
zero-sum-free. It fixes the displayed tensor, which therefore
witnesses both obstructions. Averaging and the formation of
these sums and quotients commute with scalar extension, so the
rational targets are nonzero. Apply Proposition~\ref{p:sharpquot}
and Theorem~\ref{t:viidav}.

For $\widehat\Pi=(\Z/2)^m$ take a basis followed by its sum.
The first $m$ entries are independent and the only relation
uses every entry. This includes $m=1$, when the same sign
occurs twice in distinct blocks. In each pair of elliptic
coordinates the difference of the coordinate curves realizes
the sign. For the mixed obstruction replace the last difference
by $[P_+]-[P_-]$, using the two placements of $P$. This gives
rational witnesses without extending coefficients.
\end{proof}

For an explicit family over $\Q$ take independent square
classes $q_1,\ldots,q_{m-1},-\prod_{j<m}q_j$ for distinct
positive primes $q_j$. Independence follows by taking signs
and then prime valuations modulo two. Their product represents
$-1$, so the final quadratic field is $\Q(i)$. On that pair
the difference map $(u,v)\mapsto u-v$ changes sign under
interchange. Composing it with the isomorphism
$(x,y)\mapsto(-x,iy)$ to $y^2=x^3+x-1$ gives a map descending
to $\Q$, since conjugation also negates the isomorphism.
The last zero-cycle has image in the elliptic group equal to
$[2](0,i)$ over $\Q(i)$, recovering twice the point of
Proposition~\ref{p:kahnmixed}. The argument establishes
optimal degrees for these families. Corollary~\ref{r18:kahnminimal} below proves minimality of
the dimension in the multiquadratic case.

\begin{proof}[Proof of Theorem~\ref{Z}]
Theorems~\ref{t:viicoin} and~\ref{t:viidav} give the upper bounds
and their abelian form. Theorem~\ref{t:sharpall} realizes both
obstructions on the same variety. The two levels of relations follow
from Theorems~\ref{t:viinum} and~\ref{t:viiproject}.
\end{proof}

\section{A presentation of all transfer relations by points and curves}\label{s:chow7}
The idempotents of Theorem~\ref{t:viiproject} test relations over a
coefficient ring of zero-cycles. We now give a presentation that
requires no Chow group as a coefficient ring. There are two kinds
of relations. A curve and one rational function give an explicit
sum of symmetric powers of points. A matrix of endomorphisms imposes
the relations with the weight-zero factors. We will distinguish
this presentation from a terminating decision method. Already over
$\C$ the test of vanishing in a family has a geometric asymmetry
between affirmative and negative answers.

\subsection{Symmetric powers of the group of points}
Use the notation of Sections~\ref{s:kahncycles} and~\ref{s:viichow}.
In particular $\Omega$ is an algebraic closure of $k_0$,
$\Gamma=\operatorname{Aut}(\Omega/k_0)$ and $\cD_d$ is the
space of weight-zero divisor products of dimension $d$, identified
with its base change to $\Omega$. Its multiplication table and
relations are given by Theorem~\ref{t:viinum}. All vector spaces in
this section have rational coefficients.

The description of zero-cycles by products and symbols has a
substantial history. The nilpotence of the augmentation ideal comes
from Bloch and Beauville \cite{BlochZeroSeven,BeauvilleCH}.
Gazaki \cite{GazakiSeven} identifies the successive quotients of her
filtration, after inverting the appropriate factorials, with symmetric
quotients of the groups of Somekawa \cite{SomeSeven}. Over an
algebraically closed field the curve relations below are the
diagonal form of the corresponding reciprocity relations. We prove
the rational ring formula directly, in order to track all maps
used in the mixed relations.

Put $V=A(\Omega)\otimes_\Z\Q$, write $v_a$ for the image of a point
$a$, and let $T=\bigoplus_{s=0}^g\operatorname{Sym}^s V$ with products
truncated above $g$. For $1\le s\le g$ let $J_s$ be the rational
span of
\begin{equation}\label{eq:chow7moment}
 \sum_{u\in C'(\Omega)}\operatorname{ord}_u(h)\, v_{\alpha(u)}^s ,
 \quad
 \alpha:C'\longrightarrow A_\Omega,\qquad
 h\in\Omega(C')^\times,
\end{equation}
where $C'$ ranges over smooth projective integral curves over
$\Omega$. Only finitely many orders are nonzero in any one sum.
Set $J_0=0$ and $J=\bigoplus_s J_s$.

\begin{lem}[Logarithms and curve relations]\label{l:chow7log}
The space $J$ is a graded ideal, $J_1=0$, and there is a
$\Gamma$-equivariant algebra isomorphism
\[
 T/J \xrightarrow{\ \sim\ }(\mathrm{CH}_0(A_\Omega),*),
 \qquad
 v_a\longmapsto \ell(a)=
 \sum_{j=1}^g\frac{(-1)^{j-1}}j([a]-[0])^{*j}.
\]
The degree-$s$ component maps to Beauville weight $s$.
Every geometric endomorphism $f$ acts by $\operatorname{Sym}^s f$
on the presentation and by $f_*$ on the right.
\end{lem}
\begin{proof}
The augmentation ideal of zero-cycles has vanishing $(g+1)$st
power by Corollary~\ref{c:viiind} over $\Omega$, restricted to
dimension zero. The logarithm and exponential identities in this
commutative nilpotent ideal are polynomial identities over $\Q$.
Since $[a+b]=[a]*[b]$, we have
$\ell(a+b)=\ell(a)+\ell(b)$. The logarithm extends linearly to
$V$, and products of more than $g$ logarithms vanish. This
defines an algebra map from $T$, surjective because
$[a]=\exp_*(\ell(a))$ and the points generate. It respects weights
since $[n]_*\ell(a)=n\ell(a)$, with the eigenvalues $n^s$
distinct for a fixed integer $n>1$.

A principal divisor pushed to $A_\Omega$ is zero in Chow. Replace
its point classes by exponentials and separate the weights to see
that the map kills $J_s$ for every $s$. Conversely map the group
algebra $\Q[A(\Omega)]$ to $T$ by sending the basis element at $a$
to $\exp(v_a)$. This is a surjective algebra map since its values
multiply by the group law and their logarithms give the generators.
The kernel of the map from the group algebra to the Chow group is
linearly spanned by pushed principal divisors. Indeed the defining
relations on integral curves can be taken on their normalizations,
which are smooth over $\Omega$. Conversely every pushed relation
vanishes by proper functoriality \cite[Chapter~1]{FultonFive}.
The images of these divisors in $T$ lie in $J$ by the exponential
formula and the degree-zero identity for principal divisors. Lifting
any element of the kernel of $T\to\mathrm{CH}_0$ to the group algebra
therefore proves that this kernel is exactly $J$, so $J$ is an ideal.

To verify $J_1=0$, choose a base point on $C'$ and subtract its
image under $\alpha$. The resulting map factors through the
Jacobian by the universal property
\cite[Proposition~6.1]{MilneJacSeven}. A principal divisor maps to
zero there and the subtracted constant contributes zero by degree.
In genus zero the map is constant, with the same conclusion.
Finally $f_*[a]=[f(a)]$ and pushforward by a homomorphism respects
the Pontryagin product. The formula for $f_*$ and equivariance
under field automorphisms follow on the generators.
\end{proof}

Allowing $s$ different maps $\alpha_i$ in \eqref{eq:chow7moment}
and replacing $v_{\alpha(u)}^s$ by $\prod_i v_{\alpha_i(u)}$
gives the same span. Indeed multiply this product by $s!$ and
use the alternating sum of the $s$th powers of the subset sums.
Each subset sum comes from an actual sum of morphisms to $A$.
This explains the use of symmetric symbols with a single map.

\subsection{The mixed relations before taking invariants}
The ring on symbols will have bidegrees $(s,d)$ for the point
degree and the curve degree, respectively. Define
\[
 F_{s,d}=\operatorname{Sym}^s V\otimes\cD_d,\qquad
 F=\bigoplus_{s+d\le g}F_{s,d},\qquad s,d\ge0 ,
\]
where the last inequality on the indices is understood in the sum.
Use the ordinary symmetric product and the multiplication table of
$\cD$, setting products across the boundary to zero. A divisor
product of codimension $g-d$ has weights only from zero to $g-d$
by Lemma~\ref{l:viipair}, so this truncation is required by the
target ring.

For each $d$ take the construction of the projector $E_d$ in
Theorem~\ref{t:viiproject} over the algebraically closed field
$\Omega$, with a rational basis of $\cD_d$. In this case every
entry has the form $\sum_j c_j(f_j)_*$ for geometric endomorphisms
$f_j$. For fixed $s$ replace each such entry by
$\sum_j c_j\operatorname{Sym}^s(f_j)$ to obtain a matrix $B_{s,d}$
on $F_{s,d}$. Symmetric power is applied to each endomorphism
separately, including the convention $\operatorname{Sym}^0(f)=1$.
The expressions come from the finite linear systems and interpolation
in that theorem and Lemma~\ref{l:viiaction}. They use divisor
intersection numbers, isogenies and endomorphisms. In particular
their construction never asks whether a proposed zero-cycle
relation is true.

\begin{thm}[Point and curve presentation]\label{t:chow7present}
In the indicated bidegrees define
\[
 N_{s,d}=J_s\otimes\cD_d+(1-B_{s,d})F_{s,d},
 \qquad N=\bigoplus_{s+d\le g}N_{s,d}.
\]
Then $N$ is a $\Gamma$-stable ideal independent of the choices.
For the transferred algebra of Section~\ref{s:vii} one has
\[
 R \simeq (F/N)^\Gamma \simeq F^\Gamma/N^\Gamma .
\]
The relations in $N^\Gamma$ are spanned by the finite orbit averages
of \eqref{eq:chow7moment} tensored with basis elements of $\cD_d$
and of $w-B_{s,d}w$ for point monomials $w$ with basis coefficients.
For inputs in $S=\operatorname{Sym} C$, first impose the numerical
ideal of Theorem~\ref{t:viinum}. In particular these are generators
and relations over $\Q$ without taking a zero-cycle group as input.
\end{thm}
\begin{proof}
Over $\Omega$, send a point variable to its logarithm and a pure
factor to its weight-zero representative. The truncation just
explained makes this a homomorphism. It is surjective by
Lemma~\ref{l:kahncurve} and Lemma~\ref{l:chow7log}.
Its target is graded by dimension and weight, so its kernel is the
sum of its separate kernels. In bidegree $(s,d)$ first quotient by
$J_s\otimes\cD_d$ using Lemma~\ref{l:chow7log}, and denote the
quotient map by $q$. On that quotient the remaining kernel is
$\ker E_d$ in weight $s$, by Theorem~\ref{t:viiproject}.
The matrix has $q B_{s,d}=E_d q$ by functoriality in
Lemma~\ref{l:chow7log}. Consequently $q(1-B_{s,d})$ has image
$\ker E_d$, since $E_d$ is idempotent. More explicitly, if
$E_d q(w)=0$, then $B_{s,d}w\in\ker q$ and
$w=B_{s,d}w+(1-B_{s,d})w$. The other inclusion follows from
$E_d(1-E_d)=0$. This proves the kernel formula without assuming that
$B_{s,d}$ is idempotent on the symbols before passage to the
quotient. The intrinsic kernel description proves independence,
the ideal property and Galois stability.

Every symbol, including a finite linear combination, has a finite
orbit, since the points and divisor data are algebraic over the
ground field. Any finite list of symbols is fixed by some open
normal subgroup of $\Gamma$. In positive characteristic one can
first take sufficiently high purely inseparable powers of the
coordinates to make them separable. The stabilizers are unchanged
by this operation. Averaging over a common finite quotient lifts
each invariant in the quotient and sends spanning sets of the
kernel to spanning sets of its invariant part. This proves the
second isomorphism and the assertion about the averages. The
first follows from rational Galois descent and purely inseparable
invariance as in Lemma~\ref{l:kahncurve}. Finally the map
$S\to\cD$ has the indicated numerical kernel, and invariants are
exact here by the same averaging argument.
\end{proof}

The first positive weight has no residual curve relations. This
gives an arithmetic counterpart to the numerical table, without
requiring the full group of zero-cycles over a number field.

\begin{cor}[A Mordell--Weil matrix in weight one]\label{c:chow7mw}
Let $k_0$ be a number field and let $L$ be the N\'eron--Severi
extension of Lemma~\ref{l:kahncurve}. For $0\le d<g$ put
\[
 U_d=\bigl(A(L)_\Q\otimes\cD_d\bigr)^\Pi .
\]
The weight-one part of $R_d$ is the image of an explicit idempotent
on $U_d$. In particular it is finite-dimensional and its dimension
is the trace of that idempotent. This gives the multiplication table
of $R$ modulo all weights at least two, given the weight-zero data,
Mordell--Weil bases and the endomorphism and Galois actions over a
finite extension.
\end{cor}
\begin{proof}
For a finite extension $M/k_0$ in $\Omega$ we have
$V^{\operatorname{Gal}(\Omega/M)}=A(M)_\Q$. Indeed any invariant
vector is a rational multiple of a point over a finite Galois
extension of $M$. Averaging the conjugates of that point expresses
the vector as a rational multiple of their sum, defined over $M$.
The reverse inclusion is immediate. Since $\cD_d$ is defined over
$L$, this gives $F_{1,d}^\Gamma=U_d$.

Take $M/k_0$ finite Galois containing $L$ and defining all the
endomorphisms in $B_{1,d}$. Let $P$ denote averaging on
$A(M)_\Q\otimes\cD_d$ over $\operatorname{Gal}(M/k_0)$. Use the
operator $P B_{1,d}|_{U_d}$. Since $J_1=0$, applying $B_{1,d}$
to any input preserves its class in $F_{1,d}/N_{1,d}$ and
annihilates $N_{1,d}$, by the proof of
Theorem~\ref{t:chow7present}. On invariant inputs averaging
preserves the class as well. Thus the operator preserves the
quotient and kills its kernel, proving idempotence and the image
formula. Finite dimension follows from Mordell--Weil
\cite[\S20]{MilneKAV}, and an idempotent has eigenvalues only
zero and one with no nontrivial Jordan blocks. Multiply weight
zero by the chosen weight-one representatives using the pure
multiplication table and then apply the operator in the resulting
degree, taking zero above the boundary. Two positive weights
multiply to zero in the indicated quotient. This gives all
structure constants.
\end{proof}

For an algebraic extension of a finite field every geometric point is
torsion, so $V=0$ and the presentation becomes the finite numerical
table on invariants. In the opposite direction, on a complex abelian
variety the point relations cannot in general be replaced by a finite
table. We will quantify this difference in every positive point
degree. First we make precise how to verify an individual relation.

\subsection{Certificates for vanishing}
For a complex algebraic family of symbols the following version of
the symmetric-product description of Mumford and Roitman
\cite{MumfordFive,RoitSeven} gives a countable list of algebraic
tests. By an algebraic test on a complex variety $Y$ we mean
membership in the image of a constructible set by a morphism of
finite type to $Y$. Such a test defines a constructible subset by
Chevalley's theorem \cite{GradStacks}. In particular it can allow
finitely many auxiliary algebraic unknowns.

\begin{prop}[A countable family of affirmative tests]\label{p:chow7yes}
Let $k_0=\C$ and let $Y$ be a complex variety. Fix a finite
expression in point variables with values given by morphisms
$Y\to A$, rational coefficients and fixed pure factors in $\cD$.
The locus where its image in $R$ is zero is a countable union of
sets given by algebraic tests. This also applies if one uses point
classes in place of their logarithms. For fixed expression and
matrices the tests are indexed by finite tuples of nonnegative
integers.
\end{prop}
\begin{proof}
Replace each point class by the exponential of its logarithm.
Split into bidegrees and apply the matrices of
Theorem~\ref{t:chow7present}. By its proof, vanishing is exactly
the vanishing of each coordinate of $qB_{s,d}w$ in zero-cycles.
Expand the logarithms as finite sums. Pontryagin products of point
classes add their points, so clearing a common denominator gives
a finite list of differences $D^+-D^-$ of effective zero-cycles
varying as sums of morphisms. Unequal degrees give an empty locus.
For one difference of equal degrees $n$ we claim that vanishing
with rational coefficients is equivalent to the existence of
integers $m>0$, $r\ge0$, an effective cycle $B$ of degree $r$
and a morphism
\[
 u:\mathbb P^1\longrightarrow\operatorname{Sym}^{mn+r} A,\qquad
 u(0)=mD^++B,\qquad u(\infty)=mD^-+B .
\]
Here the symmetric power of a variety parametrizes unordered points
with multiplicity.

For necessity write $m(D^+-D^-)$ as a sum of pushed divisors of
functions on smooth projective curves, absorbing negative signs by
inversion. Each nonconstant function defines a finite map to
$\mathbb P^1$. Its fibers pushed to $A$ give a morphism to a
symmetric power. Indeed on a smooth curve the fibers are effective
Cartier divisors of constant degree flat over $\mathbb P^1$ and hence
give the usual map to the symmetric power of the curve
\cite[Corollary~3.9 and Theorem~3.13]{MilneJacSeven}. Applying the given morphism to $A$
gives the desired family. Add these families to obtain endpoints
$P,Q$ with $P-Q=m(D^+-D^-)$. Adding the constant cycle $mD^-$
makes the endpoints $mD^++Q,mD^-+Q$ as required. If the original
difference is zero as a cycle use a constant morphism.

Conversely pull back the finite surjection
$A^{mn+r}\to\operatorname{Sym}^{mn+r}A$ along $u$. Normalize a
reduced component dominating $\mathbb P^1$ to get a smooth
projective curve with a finite map of degree $e>0$ to $\mathbb P^1$.
At each point of the curve its coordinate maps to $A$ list the
entries of $u$ at the image point. Push the principal divisor of
the pulled-back parameter through all these coordinate maps and
sum. The result is $em(D^+-D^-)$, since the multiplicities over
each endpoint sum to $e$. This is zero in Chow and we can divide
by $em$.

For fixed $m,r$ embed the target symmetric power projectively.
For fixed degree $b\ge0$ a morphism $u$ is given by a tuple of
homogeneous polynomials of degree $b$ in two variables without
a common zero. The latter is an open condition by properness of
$\mathbb P^1$. Substitution in the homogeneous equations of the
target imposes finitely many coefficient equations. The two endpoint
equalities are closed conditions with $B$ ranging over the projective
variety $\operatorname{Sym}^r A$. Thus projection gives an algebraic
test for each triple $(m,r,b)$. Every morphism occurs since every
line bundle on $\mathbb P^1$ is of the form $\mathcal O(b)$ and
the pullback of the chosen hyperplane bundle is generated by
sections. The finite list of coordinates requires only a finite
tuple of triples.
\end{proof}

This result gives finite witnesses for individual equalities.
It does not specify how far to search. For coefficients in an
effectively presented algebraically closed field of characteristic
zero with the relevant equations and matrix data supplied, the
tests can be enumerated and each fixed test decided by elimination.
The next section rules out a corresponding countable family for
the complementary condition over $\C$.

\section{Independent translates in all admissible bidegrees}\label{s:generic7}
We now work on a fixed complex abelian variety $A$. We ask which
relations can hold on jointly generic points when the coefficients
are allowed to be arbitrary pure classes. For one point and pure
coefficient $[0]$ this question is related to Voisin's loci
of points with vanishing Pontryagin powers \cite{VoisinZeroSeven}.
In fact $[a]-[0]=\ell(a)*u$ with $u$ a unit, by the exponential
formula, so the vanishing of the two kinds of powers agrees.
We use the differential-form method of Mumford and the support
argument of Bloch and Srinivas
\cite{MumfordFive,BSFive,VoisinFive}. The calculation below keeps
the pure coefficient and all point variables.

\subsection{The translation correspondence}
Write $Y=A^m$, with $m\ge1$, and let $1\le s$, $0\le d$,
$s+d\le g$. A coefficient list $(x_\alpha)_{|\alpha|=s}$ in
$\cD_d$ defines the family
\begin{equation}\label{eq:generic7}
 F_x(a_1,\ldots,a_m)=
 \sum_{|\alpha|=s}
       \ell(a_1)^{*\alpha_1}*\cdots*
       \ell(a_m)^{*\alpha_m}*x_\alpha
       \quad\text{in }\mathrm{CH}_d(A).
\end{equation}
Multi-indices are nonnegative and exponent zero gives $[0]$.
Choose a countable algebraically closed subfield $k\subset\C$
defining the variety, its group law and cycle representatives of
a rational basis of all $\cD_d$. This choice is possible by their
finite dimensions. A tuple is generic over $k$ if the corresponding
point of $Y$ over $k$ is its generic point, with residue field
embedded in $\C$.

\begin{thm}[Independence with pure coefficients]\label{t:generic7}
If the tuple is generic over $k$, then $F_x(a_1,\ldots,a_m)=0$
if and only if every $x_\alpha=0$. Thus over such a tuple all
relations in the polynomial algebra on its logarithms with coefficients
in $\cD$ follow from the multiplication table in $\cD$ and the
truncation $s+d\le g$.
\end{thm}
\begin{proof}
We give the cohomological calculation with the factor on the left
acting as parameter space. For an integral vector $b=(b_i)$ put
$h_b(a)=\sum_i b_i a_i$. For a cycle $x$ of dimension $d$ let
$Z(b,x)$ be the pushforward of $[Y]\times x$ under the automorphism
\[
 (a,t)\longmapsto (a,t+h_b(a))
 \qquad\text{of }Y\times A .
\]
Its fibers are $[h_b(a)]*x$. Expand \eqref{eq:generic7} using
the polynomial logarithm. This gives a rational combination $Z$ of
such correspondences defined over $k$ with the prescribed fibers.

Suppose the value at a generic tuple is zero. The class of its
generic fiber then vanishes over $k(Y)$ with rational coefficients.
For clarity, the rational equivalence over $\C$ involves only
finitely many cycles, functions and equations, so is defined over
a finitely generated extension of $k(Y)$. Spread the resulting
zero class over a nonempty smooth open of an integral model of this
extension over $k(Y)$. This uses the direct limit of Chow groups
over the opens and is possible in characteristic zero. Restriction
to a closed point by refined pullback gives vanishing over a finite
extension, and transfer back multiplies the class by a nonzero
integer. By localization \cite[Chapters~1 and 6]{FultonFive} and
extension to $\C$, $Z$ is therefore represented by a cycle supported
over a proper closed subset of $Y$.

Consequently the correspondence from the target to the parameter
space induces the zero map
\[
 Z^*:H^{s+d,d}(A)\longrightarrow H^{s,0}(Y).
\]
Indeed write $n=\dim Y$. Pair the image with any class of type
$(n-s,n)$ on $Y$. On a resolution of every supporting component
the projection to $Y$ has rank at most $n-1$, so the pulled-back
representative of this complementary class vanishes by its
antiholomorphic degree. The projection formula for integration and
Hodge duality give the claim, as in Lemma~7.3~\cite{series4}.

To compute the same map directly, let $H=H^{1,0}(A)$.
For $x\in\cD_d$ define
\[
 D_x:\bigwedge^{s+d}H\otimes\bigwedge^d\overline H
       \longrightarrow\bigwedge^s H
\]
by pulling the form back under addition $A\times A\to A$ and
integrating the second factor over $x$. On invariant one-forms the
pullback is the sum of the two copies. Thus one keeps the terms
with precisely $s$ holomorphic factors on the first copy and pairs
the remaining $(d,d)$ part with $x$. For $Z(b,x)$ the same
calculation gives $h_b^*D_x$. Indeed its integral formula replaces
the first argument of addition by $h_b(a)$.

The map $x\mapsto D_x$ is injective on $\cD_d$. A nonzero $x$ has
a nonzero complementary divisor pairing by Lemma~\ref{l:viipair}.
Hence in a basis $\omega_1,\ldots,\omega_g$ of $H$ there are index
sets $I,J$ of size $d$ with
$\int_x\omega_I\wedge\overline\omega_J\ne0$, writing wedge products
in increasing order. Choose $s$ indices $K$ disjoint from $I$,
possible since $s+d\le g$. In
$D_x(\omega_{I\cup K}\wedge\overline\omega_J)$ the coefficient of
$\omega_K$ is up to sign exactly this nonzero pairing, since only
one choice of the first $s$ factors gives that basis element.
Here we have used the exterior algebra description of cohomology
of a complex torus \cite{MilneKAV,HodgeFive}.

Finally pull the resulting map on $Y$ back by the homomorphism
\[
 \iota_c:A\longrightarrow Y,\qquad
 a\longmapsto(c_1 a,\ldots,c_m a), \quad c\in\Z^m .
\]
For $Z(b,x)$ the composite is $(\sum_i b_i c_i)^s D_x$, since
multiplication by an integer acts on holomorphic $s$-forms by
its $s$th power. To sum the logarithmic expansion, introduce one
formal variable $z$ and replace a point variable at $a_i$ by
$\exp(c_i z)$. Then a term at $h_b(a)$ becomes
$\exp((\sum_i b_i c_i)z)$ and $s!$ times its coefficient of $z^s$
is exactly the multiplier just computed. The truncated logarithm
of $\exp(c_i z)$ equals $c_i z$ modulo $z^{g+1}$. Consequently
\[
 0=\iota_c^* Z^*=s!\sum_{|\alpha|=s} c^\alpha D_{x_\alpha}
 \qquad(c\in\Z^m).
\]
Interpolation on $\{0,\ldots,s\}^m$ gives $D_{x_\alpha}=0$ for
every $\alpha$, so injectivity gives $x_\alpha=0$. The converse
is immediate. Different bidegrees cannot cancel by dimension and
Beauville weight, and degree $s=0$ just recovers the pure coefficient
ring. This proves the last assertion.
\end{proof}

The inequality on the bidegree was used twice. Above the boundary
the Chow class is forced to be zero by its weight. At and below
the boundary the extra holomorphic indices recover each pure
coefficient independently. This leads to an exact size calculation
even if the original variety and its divisor classes are defined
over a number field.

\begin{cor}[Size of the geometric algebra]\label{c:sizechow7}
Let $R_{d,s}$ denote the weight-$s$ part of dimension $d$ over
$\C$. For $s>0$, $d\ge0$ and $s+d\le g$, its rational dimension
is $|\C|$. There is one family of $|\C|$ points whose logarithms
generate over $\cD$ a polynomial algebra with exactly the truncation
relations above the boundary, in all these bidegrees simultaneously.
In particular no countable generating set suffices for the full
algebra over $\Q$.
\end{cor}
\begin{proof}
Take a transcendence basis of $\C/k$ and split it into $|\C|$
disjoint sets of size $g$. This cardinality follows since the
algebraic closure of a rational field over countable $k$ in an
infinite set of variables has cardinality the larger of $\aleph_0$
and that of the set. For each block embed $k(A)$ in $\C$ by
sending a fixed separating transcendence basis to the block and
extending to its finite algebraic extension. The resulting points
are jointly generic on every finite product of distinct positions.
Indeed a list of $m$ positions has field of definition containing
$mg$ independent elements as values of rational functions. Its
closure over $k$ has dimension at least $mg$ and therefore equals
the integral variety $A^m$. Apply Theorem~\ref{t:generic7} on
each finite list.

Every $\cD_d$ is nonzero for $0\le d\le g$, since the $(g-d)$th
power of a symmetric ample divisor has nonzero pairing with its
$d$th power. Fixing a single such coefficient and taking the $s$th
powers of the selected logarithms now gives the lower bound.
The upper bound follows from the presentation by complex points
in Theorem~\ref{t:chow7present}. Countably many generators over
$\Q$ could span at most countably many monomials.
\end{proof}

\subsection{A limit on uniform tests for the relations}
For one fixed variety, a countable supply of positive certificates
might suggest testing inequality in parallel by a second countable
supply. Torsion points obstruct this strategy even when the
coefficients and bidegrees are fixed in advance.

\begin{thm}[No countable algebraic certificates for nonvanishing]\label{t:nocert7}
Assume a nonzero coefficient list in \eqref{eq:generic7} with
$1\le s\le g-d$. The zero locus in $A^m(\C)$ is Zariski dense,
is a countable union of proper Zariski closed subsets and contains
no nonempty Zariski open subset. The nonvanishing locus is not a countable union
of constructible sets. In particular neither a finite collection of
algebraic tests for equality nor a countable collection of algebraic
witnesses for inequality suffices on the full parameter space.
\end{thm}
\begin{proof}
All tuples of torsion points belong to the zero locus because
$\ell$ is additive with values in a rational vector space and
$s>0$. Such tuples are dense for the complex topology, as is seen
by taking rational coordinates in a lattice basis of the complex
torus. They are therefore Zariski dense. The countable union
of constructible sets follows from Proposition~\ref{p:chow7yes}.
We prove the stronger closed-set assertion directly. The general
solvability statement of Lemma~10.1~\cite{series4} is not needed.
For a zero $y$ take its irreducible closure $B$ over the countable
field $k$ inside $Y$. The value at $y$ is the base change of the
generic value over $k(B)$. Descent by spreading and transfer, as
in the proof of Theorem~\ref{t:generic7}, gives zero over $k(B)$.
On the smooth locus of $B$ the translated products defining $Z$
are correspondences with these prescribed fibers. Localization
gives a nonempty open $U\subset B$ on which the class itself
vanishes. Refined restriction to points gives zero throughout
$U(\C)$.

For $b\in B(\C)$ outside $U$, take an integral curve in $B_\C$
through $b$ meeting $U$. Such a curve exists by finite Noether
normalization on an affine neighborhood. A line through the image
of $b$ can be chosen outside the image of the complement of $U$
except at finitely many points, as the latter image is closed of
smaller dimension. Any component of the inverse image through $b$
has dimension at least one by the number of defining equations,
and dominates the line by finiteness. Take its projective closure
and normalize. On the resulting smooth projective curve $C$ the
translated products again give a correspondence to $A$. A point
above $b$ is rationally equivalent to a difference of effective
divisors supported over $U$. Indeed add a sufficiently large
multiple of a point over $U$ and move the resulting divisor in
its base-point-free linear system away from the finitely many
excluded points. Acting on this relation by the correspondence
gives $F_x(b)=0$. Thus each $B_\C$ lies in the zero locus, and
there are only countably many such $B$ because $k$ is countable.

Every nonempty open contains a tuple generic over $k$. Indeed enlarge $k$ by
coefficients defining the open and take the algebraic closure
inside $\C$, which remains countable. An embedding of the function
field of the resulting variety into $\C$ provides such a tuple.
Theorem~\ref{t:generic7} gives nonvanishing there, so each closed
set in the union is proper.

If the complementary locus were a countable union of constructible
sets, none of those sets could be dense, since a dense constructible
subset of an irreducible variety contains a nonempty open and would
meet the torsion tuples. Their closures are therefore proper closed
subsets. Adjoin coefficients defining all these closures to $k$
and again take the algebraic closure in $\C$. A tuple generic over
this countable field avoids every one of them but gives a nonzero
value by Theorem~\ref{t:generic7}, a contradiction. The complement of
a finite union of constructible sets is constructible. This excludes
the finite equality test as well.
\end{proof}

The obstruction concerns algebraic tests in families of complex
points. It has a direct consequence for the symmetric-product
witnesses. For any proposed uniform bound on their integer parameters
only finitely many tests remain. They cannot detect all vanishing
instances in the preceding theorem. The obstruction gives no
undecidability assertion for encoded points over a fixed number
field. The structural presentation of the relations and the
arithmetic search for particular witnesses are separate problems.

\begin{proof}[Proof of Theorem~\ref{AD}]
Theorem~\ref{t:chow7present} identifies the kernel before
descent and proves that averaging gives the entire kernel on
invariants. Apply Theorem~\ref{t:generic7} to each homogeneous
component. Different dimensions and weights are independent by
the dimension grading and the eigenspace decomposition under $[2]_*$,
so this also treats inhomogeneous relations.
\end{proof}

\section{Degree bounds at fixed dimension}\label{r18:kahn}
There are two distinct arithmetic questions in
\cite[Remarks~6.1(2), Question~6.3]{KahnCL}. For transfers the
curve factors may be taken over the N\'eron--Severi field.
For membership in the ordinary divisor algebra the zero-cycle
coefficients can require a further field. Here we determine sharp bounds depending only on the dimension.

\subsection{A restriction in each Beauville weight}
Use the rational Chow algebra $R$ of Section~\ref{s:vii} over
an arbitrary field. Let $R_{d,s}$ be its subspace of cycles of
dimension $d$ and Beauville weight $s$, so that $[n]_*$ acts by
$n^{2d+s}$. Recall that $d,s\ge0$ and $d+s\le g$.
For a symmetric ample class $\theta$ defined over the ground field put
\[
 \nu=\deg(\theta^g)/g!,\qquad
 c_\theta=\theta^{g-1}/\bigl(\nu(g-1)!\bigr)\in R_{1,0}.
\]
Here the power of $\theta$ is an intersection power. We continue
to write $*$ for the Pontryagin product.

\begin{thm}[The dimension and weight bound]\label{r18:kahncut}
If $r=2d+s-g>0$, then
\[
 c_\theta^{*r}* -\ :\ R_{g-d-s,s}\ \xrightarrow{\ \sim\ }\ R_{d,s}.
\]
Consequently the only possible nonzero component of the
indecomposables of Corollary~\ref{c:viiind} above $2d+s=g$
is $(d,s)=(1,0)$ for $g=1$. In Theorem~\ref{t:viicoin}
one may intersect the pure range with
$d\le\max(1,\lfloor g/2\rfloor)$ and the mixed range at
weight $s>0$ with $d\le\lfloor(g-s)/2\rfloor$.
\end{thm}

\begin{proof}
Over the algebraic closure, Beauville's action
\cite[Theorem~4.2]{BeauvilleSL18} has operators
\[
 Xz=\theta\cdot z,\qquad Yz=c_\theta*z,\qquad
 Hz=(g-2d-s)z\quad(z\in R_{d,s}).
\]
The formula uses codimension $g-d$ in the usual expression for $H$.
The geometric divisor algebra is closed under intersection and
under Pontryagin product by \cite[Theorem~2]{KahnCL}.
The two operators are defined over the base, so they preserve the
invariant subspace by Lemma~\ref{l:kahncurve}. They leave $s$
unchanged. Thus each fixed-$s$ sum is a locally finite
$\mathfrak{sl}_2(\Q)$-module, even if the zero-cycle input is infinite
dimensional. In a finite-dimensional simple module $Y^r$ is an
isomorphism from weight $r$ to weight $-r$ by the usual weight
string. Every vector belongs to a finite-dimensional submodule
and these submodules are semisimple. The same isomorphism follows
on the entire fixed-$s$ space, with the two dimensions as claimed.

The isomorphism factors a class above the indicated line into
$r$ copies of $c_\theta$ and a lower-dimensional class. If the
last class is a scalar and $r=1$, the dimension and weight force
$g=1$. Otherwise the result lies in the square of the augmentation
ideal. The generators in Theorem~\ref{t:viicoin} can be chosen
homogeneous in both indices by decomposing the zero-cycle input.
Starting with the full set, replace a discarded homogeneous class
by the displayed factorization. The factor of lower dimension
has an expression using generators of at most that dimension,
since dimensions are nonnegative and additive. Induction proves
the asserted truncations. The pure degree-one generators span
$c_\theta$, so the replacements require no extra curve.
\end{proof}

\subsection{Optimality and the smallest multiquadratic examples}
A mixed obstruction requires a nonconstant coefficient in the
Galois representation. An elliptic twist can supply that
coefficient in a single geometric dimension.

\begin{thm}[Sharp bounds at every dimension]\label{r18:kahnsharp}
Among abelian varieties of dimension $g\ge1$ the least uniform pure
and mixed bounds are respectively
\[
             \max(1,\lfloor g/2\rfloor),\qquad
             \lfloor(g-1)/2\rfloor .
\]
Each assertion holds even allowing the other family in all
degrees. The lower bounds occur over number fields. More precisely,
for a fixed multiquadratic extension $L/k_0$ of rank $m\ge1$,
mixed degree $m$ occurs already in dimension $2m+1$.
\end{thm}

\begin{proof}
We may increase dimensions by taking a product with an additional
abelian variety over the same field. Projection back is surjective
on transferred algebras by the section at the origin and
\cite[Theorem~1]{KahnCL} over the separable closure. It respects
Pontryagin products. It sends weight-zero curves to weight-zero
curves or zero and preserves the degree of zero-cycles.
Averaging over a common Galois field and then descending the
coefficients to the smaller curve field as in
Theorem~\ref{t:kahntransfers} shows that the two generating families
map into their respective spans without increasing their bounds.
Thus a lower bound survives the product.

For pure degree $r\ge2$ use rank $r-1$ in
Corollary~\ref{c:sharpabel}, of dimension $2r$. In degree one
one needs the nonzero numerical curve on an elliptic curve, since
mixed classes have zero numerical image. For mixed degree zero
use the point of infinite order on $y^2=x^3+x+1$ from
Section~\ref{s:sharp}. Its difference from the origin has
degree zero and is nonzero in rational Chow. These observations
handle the small dimensions.

Let $\chi_1,\ldots,\chi_m$ be a basis of the sign characters of
$\Pi=\operatorname{Gal}(L/k_0)$ and let $\chi=\prod_i\chi_i$.
Use the first $m$ two-coordinate blocks $B_i$ of
Corollary~\ref{c:sharpabel} for these basis characters. As last
block take the quadratic twist $B$ of $y^2=x^3+x+1$ by $\chi$.
Over $L$ its elliptic point $P$ corresponding to $(0,1)$
transforms by $\chi$. The last block is geometrically nonisogenous
to every preceding one. Its N\'eron--Severi action is trivial,
and the other blocks together still have field $L$. Denote by
$v_i$ the difference of the two coordinate curves in block $i$.
The cycle
\[
                 ([P]-[0])*v_1*\cdots*v_m
\]
on the product over $L$ is invariant and hence descends.

For clarity, apply the mixed test of
Proposition~\ref{p:sharpquot} with the last point map valued in
the sign line $\Q_\chi$. Use an equivariant functional
$B(L)\otimes\Q\to\Q_\chi$ sending $P$ to $1$, obtained by
averaging a retraction of this line. Project each of the other
permutation modules to its sign line by sending the two basis
elements to $1/2$ and $-1/2$. The mixed test of the displayed
class gives $1$ in the resulting trivial tensor line.
The missing-block computation still applies because the last
block enters only through pushforward to $B$ and the Albanese
map. Two mixed factors give zero by \eqref{eq:sharpder}. Pure
factors alone give zero at the last point map. With one mixed
factor of smaller degree, a positive pure factor must occupy
a nonempty subset of the first $m$ positions. Its sign projection
vanishes because the product of the corresponding independent
characters is nontrivial. Hence mixed degree $m$ is necessary.
The example has dimension $2m+1$. Taking products as above and
using Theorem~\ref{r18:kahncut} finishes both bounds.
\end{proof}

For a prescribed multiquadratic field we can also minimize the dimension of the variety realizing the bounds.

\begin{cor}[Minimum dimension for a fixed multiquadratic field]\label{r18:kahnminimal}
For each prescribed multiquadratic extension of number fields of
rank $m\ge1$ the smallest dimensions requiring pure degree $m+1$,
mixed degree $m$, and both degrees simultaneously are respectively
$2m+2$, $2m+1$ and $2m+2$.
\end{cor}
\begin{proof}
The lower bounds follow from Theorem~\ref{r18:kahncut}.
Corollary~\ref{c:sharpabel} realizes the two simultaneous bounds.
The twist in Theorem~\ref{r18:kahnsharp} realizes the smaller
dimension for the mixed term alone.
\end{proof}

\section{Limitations and open problems}\label{s:open}
The presentation relative to zero-cycles can be infinite. It gives no general procedure for deciding rational equivalence. The degree bounds refer to generators after evaluation and do not require every individual Beauville weight to attain the maximum.

\smallskip
\noindent\textit{Question.} For a prescribed finite Galois extension
of number fields with nonabelian group $\Pi$, what is the smallest
dimension in which both Noether bounds in Theorem~\ref{Z} are
attained simultaneously? Corollary~\ref{r18:kahnminimal} answers
the corresponding question for elementary abelian $2$-groups.

\smallskip
\noindent\textit{Question.} For an abelian variety over a fixed
number field, can nonvanishing of a specified mixed class be
certified by an effective procedure on its arithmetic data?
Theorem~\ref{t:nocert7} excludes a different kind of test, one
that is constructible uniformly on complex parameter spaces.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}